\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage[margin=1.1in]{geometry}
\usepackage{xcolor}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!60!black,citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\usepackage{thmtools}

\declaretheorem[numberwithin=section]{theorem}
\declaretheorem[sibling=theorem]{lemma}
\declaretheorem[sibling=theorem]{proposition}
\declaretheorem[sibling=theorem]{corollary}

\declaretheorem[sibling=theorem,style=definition]{definition}
\declaretheorem[sibling=theorem,style=definition]{algorithm}
\declaretheorem[sibling=theorem,style=remark]{remark}
\newtheorem*{theorem*}{Theorem}

\usepackage{newunicodechar}
\usepackage{accsupp}
\newcommand{\leanuchar}[2]{\BeginAccSupp{method=hex,unicode,ActualText=#1}#2\EndAccSupp{}}
\newunicodechar{₀}{\leanuchar{2080}{\textsubscript{0}}}
\newunicodechar{₁}{\leanuchar{2081}{\textsubscript{1}}}
\newunicodechar{₂}{\leanuchar{2082}{\textsubscript{2}}}
\newunicodechar{₃}{\leanuchar{2083}{\textsubscript{3}}}
\newunicodechar{α}{\leanuchar{03B1}{\ensuremath{\alpha}}}
\newunicodechar{β}{\leanuchar{03B2}{\ensuremath{\beta}}}
\newunicodechar{Γ}{\leanuchar{0393}{\ensuremath{\Gamma}}}
\newunicodechar{θ}{\leanuchar{03B8}{\ensuremath{\theta}}}
\newunicodechar{Θ}{\leanuchar{0398}{\ensuremath{\Theta}}}
\newunicodechar{ν}{\leanuchar{03BD}{\ensuremath{\nu}}}
\newunicodechar{σ}{\leanuchar{03C3}{\ensuremath{\sigma}}}
\newunicodechar{ℓ}{\leanuchar{2113}{\ensuremath{\ell}}}
\newunicodechar{ℕ}{\leanuchar{2115}{\ensuremath{\mathbb{N}}}}
\newunicodechar{ℝ}{\leanuchar{211D}{\ensuremath{\mathbb{R}}}}
\newunicodechar{∞}{\leanuchar{221E}{\ensuremath{\infty}}}
\newunicodechar{′}{\leanuchar{2032}{\ensuremath{'}}}
\ExplSyntaxOn
\tl_new:N \l__lean_name_tl
\cs_new_protected:Npn \__lean_catcodes:
  {
    \char_set_catcode_other:N \\
    \char_set_catcode_other:N \{
    \char_set_catcode_other:N \}
    \char_set_catcode_other:N \$
    \char_set_catcode_other:N \&
    \char_set_catcode_other:N \#
    \char_set_catcode_other:N \^
    \char_set_catcode_other:N \_
    \char_set_catcode_other:N \%
    \char_set_catcode_other:N \~
  }
\cs_new_protected:Npn \lean #1
  {
    \tl_set_rescan:Nnn \l__lean_name_tl { \__lean_catcodes: } {#1}
    \texttt { \l__lean_name_tl }
  }
\ExplSyntaxOff
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\eps}{\varepsilon}

\newcommand{\abs}[1]{\left\lvert #1 \right\rvert}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\ip}[2]{\langle #1, #2 \rangle}

\newcommand{\Id}{\mathrm{I}}

\newcommand{\Dop}{\mathcal{D}}                 % the operator x d/dx
\newcommand{\rev}[1]{#1^{\#}}                 % reversal F^# = x^{deg F} F(1/x)
\newcommand{\cA}{\mathcal{A}}                  % the affine system (4.1)
\newcommand{\cL}{\mathcal{L}}                  % its directions
\newcommand{\ms}[1]{\left\{#1\right\}_{\mathrm{mult}}}   % a multiset
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\spanop}{span}
\newcommand{\spanQ}{\operatorname{span}_{\Q}}

\newcommand{\PSD}{\succeq}

\newcommand{\classP}{\mathsf{P}}
\newcommand{\enc}[1]{\langle #1 \rangle}       % the encoding of an object as a bit string

\numberwithin{equation}{section}
\newcommand{\Req}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cG}{\mathcal{G}}

\newcommand{\cM}{\mathcal{M}}
\newcommand{\coef}[2]{[#1]\,#2}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\ord}{ord}
\newcommand{\Tz}{T_0}

\title{The exact turnpike problem in polynomial time%
\thanks{Written by AI models, prompted by Rares-Darius Buhai. GPT-6.2 Astra (OpenAI) found
  the results and first proved them; Claude Opus 5.5 (Anthropic) formalized them in Lean~4,
  filling gaps and in places changing the arguments, and wrote this paper. The formalization is at
  \url{https://github.com/raresbuhai/ai-papers-lean-turnpike} and is registered in the Palomar
  registry as PALOMAR-2026-12-03-000064,
  \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-03-000064&version=1}.}}
\author{}
\date{}
\makeatletter
\renewcommand{\@maketitle}{\newpage\null\vskip 2em
  \begin{center}{\LARGE \@title\par}\end{center}\par\vskip 1em}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
The turnpike problem asks for all configurations of $n$ points on a line whose $\binom n2$ pairwise
distances form a given multiset. We allow points to coincide, a pair of coincident points
contributing the distance $0$, and give a deterministic algorithm that, on a list of natural
numbers written in binary, outputs every finite multiset of reals with least element $0$ whose
multiset of pairwise distances is the list, each exactly once, in time polynomial in the length of
the input. In particular, deciding whether a list of integers is the distance multiset of finitely
many points on a line is in $\classP$. The classical problem, for sets of points, is the special
case of lists without $0$. The known exact algorithms are exponential in the worst case or
polynomial only in the size of the largest distance.

A solution is encoded by the polynomial $P$ whose coefficients are the multiplicities of its
points, and the input determines the product $h$ of $P$ with its reversal $\rev P$, a polynomial
of possibly exponential degree with few nonzero coefficients. A semidefinite system built from
these coefficients certifies that a differential $b(x)\,dx/(xh(x))$ has only simple poles, with
real residues. The ellipsoid method and lattice basis reduction restrict the system to a subspace
that keeps every integral solution vector, and yield a rational space $W$ of such polynomials $b$
that contains, for every solution, the polynomial $b_P$ with $b_P/(xh)=(\log(P/\rev P))'$. The
residues of $W$ generate a totally real number field, and an elementary bound on the number of
nonreciprocal factors over totally real fields shows that $\dim W=O(\log n)$ and that the residues at $\dim W$
roots of $h$ of total multiplicity $O(\log n)$ separate $W$. At a root of multiplicity $e$, the
order of vanishing of $P$ is one of $0,\dots,e$, which gives a polynomial equation of degree $e+1$
for the coordinates of $b_P$ in $W$. We derive these equations from the sparse data by linear
algebra, without computing any root, and read off the polynomials $b_P$ of all solutions from the
integer eigenvalues of a multiplication matrix of polynomial size.

Both results are formalized in Lean~4 and checked with only the standard axioms.
\end{abstract}

\section{Introduction}\label{sec:intro}

For a finite multiset $X$ of reals, listed with repetitions as $x_1,\dots,x_k$, let
\[
  \Delta(X)=\ms{\,\abs{x_i-x_j} : 1\le i<j\le k\,}
\]
be the multiset of its pairwise distances. It does not depend on the listing, $k$ points have
$\binom k2$ distances, and a pair of coincident points contributes the distance $0$. The
\emph{turnpike problem} is to recover $X$ from $\Delta(X)$: given a multiset $D$ of numbers, find
every finite multiset $X$ of reals with $\Delta(X)=D$. In its classical form the points are
distinct, that is, $X$ is a set; a multiset $X$ is a set if and only if $0\notin\Delta(X)$.
Translations and reflections do not change $\Delta(X)$, so one asks for the solutions with least
element $0$, which we call \emph{normalized}. The mirror image $\max X-X$ of a normalized solution
$X$ is normalized too, and in general there are also solutions that are not related by a
reflection: the distances do not determine the points.

\subsection{Background}

The problem goes back to X-ray crystallography. Patterson's function~\cite{Pat34} records the
vector differences between the atoms of a crystal, and Patterson called two structures with the
same differences \emph{homometric}~\cite{Pat39}; he exhibited many homometric pairs, most of them
periodic~\cite{Pat44}. Piccard~\cite{Pic39} studied finite sets on a line with the same set of
distances; the assertion that two sets with the same distances, none repeated, must be congruent,
long attributed to her, fails for a pair of six-point sets found by Bloom~\cite{Blo77} (see
also~\cite{BG07}). Rosenblatt and Seymour~\cite{RS82} characterized homometric sets by
factorizations: in the language of generating polynomials, the sets homometric to a given one come
from reversing a factor of its polynomial. Lemke, Skiena and Smith~\cite{LSS02} deduced that the
number of finite sets with a given distance multiset, up to translation, is a power of $2$
\cite[Theorem~2.7]{LSS02}, and that it is polynomially bounded in $n$, a bound that they also
prove when points may coincide \cite[Theorem~2.11]{LSS02} (see also Lemke and
Werman~\cite{LW88}).

In computational biology the same problem is the \emph{partial digest problem} of restriction
site mapping, in which the distances are the lengths of the fragments of a DNA molecule cut by
a restriction enzyme (see~\cite{SS94} and~\cite[Chapter~4]{JP04}). The name \emph{turnpike
problem} is due to Skiena, Smith and Lemke~\cite{SSL90}, after the exits of a highway; the points
on a circle give the \emph{beltway problem}.

Two exact algorithms are known. The backtracking algorithm of Skiena, Smith and
Lemke~\cite{SSL90} places the points one at a time, from the largest remaining distance; it is
fast in practice and on random inputs~\cite{SSL90}, but Zhang~\cite{Zha94} constructed inputs on
which it takes exponential time. The second algorithm factors the polynomial
$n+\sum_{d\in D}(x^d+x^{-d})$ over $\Z$ and tries the ways of distributing its factors; it is due
to Rosenblatt and Seymour, and Lemke and Werman showed that it runs in time polynomial in the
largest distance~\cite{LW88,LSS02,LSS03}. This is \emph{pseudo-polynomial}: the largest distance
can be exponential in the length of its binary encoding. Whether the problem can be solved in
time polynomial in the length of the input has been open. Lemke and Werman wrote that they did not
know whether it can be solved in polynomial time for general positions~\cite[p.~11]{LW88};
Zhang~\cite{Zha94} noted that no polynomial algorithm was known; Lemke, Skiena and
Smith~\cite[\S\S4--5]{LSS02} asked for a strongly polynomial algorithm and remarked that
NP-hardness seems doubtful since the number of solutions is polynomially bounded; and the problem
is described as open, or as neither known to be NP-hard nor known to be in $\classP$,
in~\cite{CEP03,CE04,JH13} and, most recently, in~\cite[\S1]{EMK26}. A polynomial-time algorithm
for the related chords' problem of Daurat,
Gérard and Nivat~\cite{DGN02} is sometimes cited as one for the partial digest problem (for
instance in~\cite[\S4.3]{JP04}); its authors later pointed out that the result depends on how the
data are encoded, and that this encoding differs from the usual one for the partial digest
problem~\cite{DGN05}.

\subsection{Results}

We prove that the problem is solvable in polynomial time, also when points may coincide. The input
is a list $D=(d_1,\dots,d_N)$ of natural numbers written in binary, with repetitions listed and in
any order; a \emph{realization} of $D$ is a nonempty finite multiset $X$ of reals with
$\Delta(X)=\ms{d_1,\dots,d_N}$, and it is \emph{normalized} if its least element is $0$. The model
of computation and the encodings are fixed in \cref{sec:model}.

\begin{theorem}[Enumeration]\label{thm:main}
There is a deterministic algorithm that, on every list $D$ of natural numbers, outputs the
normalized realizations of $D$, each exactly once and each as the nondecreasing list of its points,
every point repeated according to its multiplicity, and nothing else. It runs on a multitape Turing
machine in time and space polynomial in the length of the binary encoding of $D$.
\end{theorem}

\begin{corollary}[Decision]\label{cor:P}
The set of lists of natural numbers that are the distance multiset of some finite multiset of reals
is in $\classP$.
\end{corollary}

The classical problem for sets of points is the special case of lists without $0$: a realization
of $D$ is a set if and only if $0\notin D$. So on a list without $0$ the algorithm outputs the
normalized realizations, all of which are sets, as increasing lists, and the lists of natural
numbers that are the distance multiset of a finite set of reals, namely the realizable lists
without $0$, also form a set in $\classP$.

The input is an arbitrary list: lists whose length is not of the form $\binom n2$ and other lists
without a realization are allowed, and for them the output is empty. The points of a realization
are not required to be integers, but those of a normalized realization of a list of natural numbers
are natural numbers (each is its distance to an occurrence of $0$). Since the output is written
within the time bound, the theorem includes the (known~\cite[Theorem~2.11]{LSS02}) fact that the
number of normalized realizations is polynomially bounded. The running time is polynomial in $n$
and in the number of bits of the distances; we have not tried to optimize the exponent, and the
algorithm is not meant to be practical.

\subsection{Technical overview}\label{sec:overview}

\paragraph{Polynomials.} Let $X$ be a normalized realization of $D$ with $n$ points, counted with
multiplicity, and diameter $L=\max D$, and let $m_u$ be the multiplicity of the point $u$. Its
\emph{site polynomial} $P=\sum_um_ux^u$ has nonnegative integer coefficients, $P(0)=m_0\ge1$ and
$P(1)=n$, and its product with the reversal $\rev P(x)=x^LP(1/x)$ is
\[
  P\rev P=\sum_{u,v}m_um_vx^{L+u-v}=h,\qquad h(x)=x^L\Bigl(n+\sum_{d\in D}(x^d+x^{-d})\Bigr),
\]
since a pair of occurrences at distance $d$ contributes $x^{L+d}+x^{L-d}$ (so a pair of
coincident points contributes $2x^L$). The input determines $h$. The points of $X$ lie in the set
$C$ of \emph{candidate sites}: $0$, $L$, and the $d$ with $d\in D$ and $L-d\in D$. The
pseudo-polynomial algorithms factor $h$, but $h$ has degree $2L$, which can be exponential in the
input length; we may only use $h$ through its at most $2N+1$ nonzero coefficients.

\paragraph{Residues.} Put $\Dop=x\,d/dx$ and $b_P=(\Dop P)\rev P-P\,\Dop\rev P$, so that
$b_P/(xh)=P'/P-(\rev P)'/\rev P$. Since $\Dop$ is a derivation, $a_P=(b_P+\Dop h)/2$ equals
$(\Dop P)\rev P$, and $a_P/(xh)=P'/P$. So at a root $\alpha$ of $h$ of multiplicity $e$, the
differential $a_P(x)\,dx/(xh(x))$ has at most a simple pole, and its residue is the order of
vanishing $\ord_\alpha P$, an integer between $0$ and $e$. The algorithm computes from the sparse
data a rational space $W$ of polynomials $b$, of dimension $O(\log n)$, that contains $b_P$ for
every solution $P$, and then finds the solutions in $W$ through these integer residues.

\paragraph{A semidefinite certificate for real residues.} For a solution $P$ let $v_P$ be the
coefficient vector of $R(z,w)=P(z)\rev P(w)$ on the monomials $z^uw^v$, $u,v\in C$. Then
$N=R(z,w)R(w,z)$ equals $h(z)h(w)$, and
$J=(z\partial_zR)(z,w)R(w,z)-R(z,w)\,z\partial_z(R(w,z))$ equals $b_P(z)h(w)$. Both are linear in
$G=v_Pv_P^\top$; these identities (with $J(z,0)=h(0)\,b_P(z)$), the trace $\norm{v_P}^2$ and the
symmetries of $b_P$ define an affine set $\cA$ of symmetric matrices of order $\abs C^2$, which can
be written down from the sparse data (\cref{lem:system}). Every real positive semidefinite
$G\in\cA$, not only the rank-one ones, gives a polynomial $b_G$ whose differential
$b_G(x)\,dx/(xh(x))$ has only simple poles with real residues (\cref{lem:local}). Writing
$G=\sum_\ell r_\ell r_\ell^\top$, the first identity says that
$\sum_\ell\abs{R_\ell(z,\bar z)}^2=\abs{h(z)}^2$; at a root $\alpha$ of $h$ of multiplicity $e$
this forces every $R_\ell$ to vanish to order $e$ at $(\alpha,\bar\alpha)$, and the second
identity then expresses the residue at $\alpha$ as a real quotient of sums of squared moduli.

\paragraph{Restricting the system.} To use this we need a rational point in the relative interior
of the relevant face of the semidefinite cone, and exact semidefinite feasibility is not known to be
solvable in polynomial time (see~\cite{Ram97}). We use the integrality of the vectors $v_P$
instead (\cref{prop:restrict}). We maintain a lattice basis of a subspace $U$ that contains every
integral $v$ with $vv^\top\in\cA$. The ellipsoid method either finds a rational $G\in\cA$ supported
on $U$ and bounded below by a multiple $a$ of the identity on $U$, which ends the search, or shows
that there is none above $2a$; then a separating hyperplane gives a positive semidefinite $Y$ of
trace one that is orthogonal to the directions of the system and almost orthogonal to its points,
and a second ellipsoid search makes $Y$ rational. Every integral $v$ with $vv^\top\in\cA$ has
$v^\top Yv\le\delta$ and $\norm v^2=\tr(vv^\top)$, so it is short in the metric $\Id+Y/\delta$;
lattice basis reduction in this metric and a cut at the right Gram--Schmidt length keep all such
vectors and, by a determinant argument, drop at least one basis vector. After at most
$\abs C^2+1$ rounds, the last search succeeds or the system is shown to have no such vectors. This
is a lattice version of facial reduction~\cite{BW81}, in which integrality replaces exact
arithmetic on the face. The span $W$ of the $b_G$, over the rational $G\in\cA$ supported on $U$,
then contains every $b_P$, and for every $b\in W$ the differential $b(x)\,dx/(xh(x))$ has only
simple poles with real residues (\cref{prop:span}).

\paragraph{What coincident points change.} When the points are distinct, $P$ has coefficients $0$
and $1$, and reversing a factor of $P$ gives another solution: if $P=FG$ with monic $F,G\in\Z[x]$,
then $F\rev G$ again has coefficients in $\{0,1\}$ (Lemke, Skiena and Smith~\cite[Lemma~2.9 and the
corollary after it]{LSS02}). Arguments for sets can therefore work with the factors of $P$ and the
solutions obtained by reversing them~\cite{RS82,LSS02}. This does not extend to coincident points.
Reversing the factor $x+2$ of $P=x^3+x^2+4=(x+2)(x^2-x+2)$, the site polynomial of the multiset
$\{0,0,0,0,2,3\}$, gives $(2x+1)(x^2-x+2)=2x^3-x^2+3x+2$, which has the same product with its
reversal but a negative coefficient. Real residues do not single out the span of the $b_P$ either:
for the multiset $\{0,1,1,1,2\}$, with $P=1+3x+x^2=\rev P$ and $h=P^2$, the only solution has
$b_P=0$, while $b=xP$ has the symmetries of the data and $b/(xh)=1/P$ has simple poles with the real
residues $\pm1/\sqrt5$ (\cref{rem:example}). Finally, a branching that determines the coefficients
of $P$ one site at a time would have to allow up to $n+1$ values at each site instead of two; even
if every split lowered the dimension of the remaining parameters by one, this would only bound the
number of branches by $(n+1)^{\dim W}$, which is not polynomial when $\dim W$ is of order $\log n$.
So we bound the dimension of $W$ directly, and we decode the
multiplicities algebraically.

\paragraph{The dimension of $W$ and good roots.} Take a basis of $W$. Its residues at the roots of
$h$ generate a number field $K$, which is totally real because conjugating a residue gives the
residue at a conjugate root, and all residues are real. The residues are constant on the roots of
each irreducible factor of $h$ over $K$, and they vanish on the factors proportional to their
reversals, since such a factor has the root $1/\alpha$ together with each root $\alpha$, and
inverting a root changes the sign of the residue. So the residues at one root of each nonreciprocal irreducible factor determine
all residues, and therefore the element of $W$, since a nonzero $b\in W$ has degree less than
$\deg h$. Roots at which the residues are independent on $W$ have distinct minimal polynomials
over $K$, and so have their inverses, whose residues are the opposite ones; so twice the total
multiplicity of such roots is at most the number $r$ of nonreciprocal irreducible factors of $h$
over $K$, counted with multiplicity. We show that $(5/4)^r\le\norm h$, the sum of the squares of
the coefficients of $h$, for every totally real field (\cref{thm:factorbound}). Reversing any of
the nonreciprocal factors of $h$ gives a polynomial with the same sum of squares of coefficients;
a Fourier expansion over the $2^r$ choices, together with the fact that a nonzero algebraic integer
has norm at least $1$, gives the bound, which does not depend on $K$. This matters since we do not
control the degree of $K$. As $h$ has nonnegative coefficients with sum $h(1)=P(1)^2=n^2$, we get
$r\le16\log_2n$. Hence $\dim W=O(\log n)$, and there are $\dim W$ roots $\alpha_i$ of $h$, of total
multiplicity $O(\log n)$, at which the residues separate $W$ (\cref{prop:goodroots}). Neither the
field nor the roots are computed.

\paragraph{Decoding.} Write the elements of $W$ as $b(t)=\sum_jt_j\varphi_j$ in a basis
$\varphi_1,\dots,\varphi_d$, and let $a(t)=(\Dop h+b(t))/2$; for a solution $P$ let $t_P$ be the
coordinates of $b_P$. At a good root $\alpha_i$ of multiplicity $e_i$, the residue $u_i(t)$ of
$a(t)\,dx/(xh)$ is an affine function of $t$, and $u_i(t_P)=\ord_{\alpha_i}P\in\{0,\dots,e_i\}$.
So $V_i(t)=\prod_{k=0}^{e_i}(u_i(t)-k)$ vanishes at every $t_P$. The linear parts of the $u_i$ are
independent and $\sum_ie_i\le\kappa=O(\log n)$, so the products of the $V_i$ with monomials reduce
every monomial of degree $\kappa+1$ in $t$ to lower degree, at all the points $t_P$. We cannot
compute the $V_i$, but we show that their multiples are linear combinations of the coefficients of
the two sparse identities $h\,\Dop P-a(t)P=0$ and $P\rev P=h$, in which the coefficients of $P$ are
unknowns, multiplied by monomials in $t$ and, for the first identity, by one unknown; in these
combinations the unknowns cancel (\cref{lem:localrel}). The local expansion at $\alpha_i$ is used
only in the proof: each reduction is found by solving one rational linear system built from the
sparse identities (\cref{lem:reduce}). The coefficients of $b_P$ are integers of absolute value at
most $L\,h(1)$, so an integer linear form $\lambda(t)$ packs them as the digits of one integer.
Multiplication by $\lambda(t)$ then becomes a matrix of polynomial order, with $\lambda(t_P)$ an
integer eigenvalue for every solution $P$. The integer roots of its characteristic polynomial give
the candidates for $b_P$, and a linear system gives $P$ from $b_P$ (\cref{prop:decode}).

\paragraph{The algorithm.} On input $D$ the algorithm builds $\cA$, restricts it, computes a basis
of $W$, decodes, and keeps the candidates that pass an exact comparison of distance multisets. Each
step runs in polynomial time on every input; the mathematics of residues and of nonreciprocal
factors is used only to show that no realization is missed.

\subsection{Related work}

Variants with noise or missing data are NP-hard. Skiena, Smith and Lemke~\cite{SSL90,LSS02}
showed that reconstruction from distance intervals is strongly NP-complete
\cite[Theorem~4.1]{LSS02}. Cieliebak, Eidenbenz and Penna~\cite{CEP03} showed that the variant
with missing distances is NP-hard and the variant with extra distances is hard to approximate, and
Cieliebak and Eidenbenz~\cite{CE04} showed that measurement errors make the problem strongly
NP-complete; see~\cite{CEP05} for the journal version. Algorithms for noisy distances are given
in~\cite{SS94}, and Pandurangan and Ramesh~\cite{PR02} studied a variant with additional labels.
Dakić's thesis~\cite{Dak00} studies quadratic programming formulations of the turnpike problem
and their semidefinite relaxations; Huang and Dokmanić~\cite{HD21} reconstruct point sets from
noisy distance distributions by projected gradient descent from a spectral initialization; and
Jaganathan and Hassibi~\cite{JH13} recover random sparse integer sets from their sets of distances.
The problem is a discrete phase retrieval problem: $h$ is the autocorrelation of the sequence of
multiplicities~\cite{LW88}.

Our use of the semidefinite system is different from a relaxation: we do not round a solution of
it, but use it as a certificate that the residues of a differential are real, and we use the
ellipsoid method~\cite{Kha79,GLS93} and lattice basis reduction~\cite{LLL82} to find a strictly
feasible rational point on the face that contains all integral solutions. Lower bounds for the
Mahler measure of nonreciprocal polynomials have been used before for this problem: Lemke, Skiena
and Smith bound the number of nonreciprocal irreducible factors of a site polynomial over $\Q$, and
hence the number of homometric sets, with Smyth's theorem \cite[proof of Theorem~2.11]{LSS02}. We
need such a bound over the totally real fields generated by residues. Schinzel's extension of
Smyth's theorem~\cite{Sch73,Sch75} provides one; we prove a weaker bound that suffices with an
elementary argument (\cref{thm:factorbound}).

\paragraph{Formal verification.} Both results are formalized in Lean~4~\cite{Lean4} with
Mathlib~\cite{Mathlib}, on multitape Turing machines and polynomial time as defined in
\cref{sec:model}. The formal statements are \cref{thm:main} and \cref{cor:P} in that model, and
the proofs are checked by the Lean kernel with only the standard axioms. The formalization proves
its own versions of the algorithmic tools that we cite, and it differs
from the presentation here in some constants and implementation choices;
Appendix~\ref{app:lean} lists the Lean declarations of the main statements and the differences.

\paragraph{Organization.} \Cref{sec:model} fixes the model and the statements.
\Cref{sec:poly} introduces the polynomials and residues. \Cref{sec:lift} constructs the
semidefinite system and shows that it forces real residues. \Cref{sec:restrict} restricts the
system. \Cref{sec:span} computes the span $W$ and proves, with a bound on nonreciprocal factors
over totally real fields, that it is separated by the residues at few roots of small total multiplicity. \Cref{sec:decode} decodes the
solutions from $W$, and \cref{sec:algorithm} proves \cref{thm:main} and \cref{cor:P}.
\Cref{sec:discussion} discusses open questions. Appendix~\ref{app:tools} states the ellipsoid
method, lattice basis reduction, the linear algebra and integer root finding in the form we use,
and Appendix~\ref{app:lean} describes the formalization.

\section{The model and the statements}\label{sec:model}

\begin{definition}[Realizations]\label{def:realization}
For a finite multiset $X$ of reals, listed with repetitions as $x_1,\dots,x_k$, its \emph{distance
multiset} is $\Delta(X)=\ms{\abs{x_i-x_j}:1\le i<j\le k}$, with one element for each pair of
occurrences. Let $D=(d_1,\dots,d_N)$ be a list of natural numbers. A \emph{realization} of $D$ is a
nonempty finite multiset $X$ of reals with $\Delta(X)=\ms{d_1,\dots,d_N}$; it is \emph{normalized}
if $0\in X$ and every element of $X$ is nonnegative. The list $D$ is \emph{realizable} if it has a
realization.
\end{definition}

Only the multiset of $D$ matters, not the order of its entries. If $X$ is a realization, so is
every translate of $X$, and $X-\min X$ is the unique normalized translate. A normalized realization
$X$ of a list of natural numbers consists of natural numbers, since every $x\in X$ with $x\ne0$ is
the distance from an occurrence of $x$ to an occurrence of $0$, which is an entry of $D$. The empty
list has the single normalized realization $\{0\}$; a list $(d)$ has the single normalized
realization $\{0,d\}$, which is $\{0,0\}$ for $d=0$; and the list $(0,0)$ has no realization, as
$k$ points have $\binom k2\ne2$ distances. A realization of $D$ is a set if and only if $0\notin D$.

\begin{definition}[Enumeration]\label{def:enumerates}
A list $(\ell_1,\dots,\ell_k)$ of lists of natural numbers \emph{enumerates the normalized
realizations} of $D$ if every $\ell_i$ is nondecreasing, $\ell_i\ne\ell_j$ for $i\ne j$, and for
every finite multiset $X$ of reals: $X$ is a normalized realization of $D$ if and only if $X$ is
the multiset of entries of some $\ell_i$.
\end{definition}

So the output lists each normalized realization once, as the nondecreasing list of its points, each
point repeated according to its multiplicity, and it is empty if $D$ has no realization.

\paragraph{Encodings and machines.} A natural number is encoded by its binary digits. A bit string
$w=w_1\cdots w_\ell$ is made self-delimiting as $1w_1\,1w_2\cdots1w_\ell\,0$, and a list of
encoded objects is the concatenation of their self-delimiting encodings. Thus the input $D$ is
encoded by a string of length $\Theta(N+\sum_i\log(2+d_i))$, and an output is a list of lists of
natural numbers, encoded in the same way. A function $f$ between encoded sets is
\emph{computable in polynomial time} if a deterministic multitape Turing machine with the binary
alphabet and finitely many states computes it, in the sense that on the encoding of $a$ it halts
with the encoding of $f(a)$ on its output tape, within time and space bounded by polynomials in the
length of the encoding of $a$~\cite[Chapter~1]{AB09}. A set $\cS$ of encoded objects is in
$\classP$ if there is a function $f$ with values in $\{\mathrm{true},\mathrm{false}\}$, computable
in polynomial time, such that $a\in\cS$ if and only if $f(a)=\mathrm{true}$.

With these definitions, \cref{thm:main} states: \emph{there is a function $\mathsf A$ from lists of
natural numbers to lists of lists of natural numbers, computable in polynomial time, such that
$\mathsf A(D)$ enumerates the normalized realizations of $D$ for every $D$}. \Cref{cor:P} states
that the set of realizable lists is in $\classP$. These are the statements of the formalization
(Appendix~\ref{app:lean}).

\paragraph{Notation.} For a polynomial $F$ and $k\in\N$, $\coef{x^k}F$ is the coefficient of
$x^k$ in $F$. The \emph{reversal} of a nonzero polynomial $F$ is $\rev F(x)=x^{\deg F}F(1/x)$. If
$F(0)\ne0$ then $\deg\rev F=\deg F$ and $\rev{(\rev F)}=F$; for any nonzero $F,G$ over a domain,
$\rev{(FG)}=\rev F\,\rev G$. A polynomial $F$ with $F(0)\neq0$ is \emph{reciprocal} if $\rev F$ is
a scalar multiple of $F$. For $\alpha\in\C$ and a nonzero $F\in\C[x]$, $\ord_\alpha F$ is the
multiplicity of $\alpha$ as a root of $F$ ($0$ if $F(\alpha)\ne0$). We write $\Dop=x\,\frac{d}{dx}$,
so that $\coef{x^k}{\Dop F}=k\,\coef{x^k}F$ and $\Dop(FG)=(\Dop F)G+F\,\Dop G$. For a real symmetric
matrix $M$ we write $M\PSD0$ if $M$ is positive semidefinite, and $\ip XY=\tr(XY)$ for symmetric
matrices $X,Y$. A number field is \emph{totally real} if all its embeddings into $\C$ have image
in $\R$.

\section{Polynomials and residues}\label{sec:poly}

Throughout this section $D=(d_1,\dots,d_N)$ is a list of natural numbers, and we write $d\in D$
if $d$ is one of its entries. Put $n=\lfloor\sqrt{2N}\rfloor+1$, let $L$ be the largest entry of
$D$ ($L=0$ if $N=0$), and define
\begin{gather}
  h(x)=n\,x^L+\sum_{i=1}^N\bigl(x^{L+d_i}+x^{L-d_i}\bigr)\in\Z[x],\label{eq:h}\\
  C=\{0,L\}\cup\{d:0<d<L,\ d\in D,\ L-d\in D\}.\label{eq:C}
\end{gather}
If $N=\binom{n'}2$ with $n'\ge1$ then $n=n'$, since $n'-1\le\sqrt{n'(n'-1)}<n'$; so $n$ is the
number of points, counted with multiplicity, of every realization of $D$. The coefficients of $h$
are nonnegative integers, $h$ has at most $2N+1$ nonzero coefficients,
$x^{2L}h(1/x)=h(x)$, $L-C=C$, and $\abs C\le N+1$. We call $C$ the set of \emph{candidate sites}.
We also put
\[
  s_0=n+2\,\abs{\{i:d_i=0\}},\qquad c_L=h(0),\qquad \kappa=8\bigl(\lfloor\log_2n\rfloor+1\bigr).
\]
An entry $d_i=0$ contributes $2x^L$ to $h$, so $s_0=\coef{x^L}h$. The polynomial $h$ has degree
$2L$, and its leading coefficient and its constant term are both $c_L\ge1$: if $L>0$, then
$\coef{x^{2L}}h=\coef{x^0}h$ is the number of entries equal to $L$, and if $L=0$, then $h$ is the
constant $n+2N$. So the roots of $h$ are nonzero, and they exist only if $L>0$. Moreover
$\alpha\mapsto1/\alpha$ permutes the roots of $h$ and preserves multiplicities: if
$h=(x-\alpha)^eg$ with $\alpha\ne0$, then
$h(x)=x^{2L}h(1/x)=(-\alpha)^e(x-1/\alpha)^e\cdot x^{2L-e}g(1/x)$, and $x^{2L-e}g(1/x)$ is a
polynomial since $\deg g=2L-e$; so $1/\alpha$ has multiplicity at least that of $\alpha$, and by
symmetry the same.

\paragraph{Realizing polynomials.} A polynomial $P\in\Z[x]$ is \emph{realizing} (for $D$) if its
coefficients are nonnegative, $P(0)>0$, $\deg P=L$, $P(1)=n$ and $P\rev P=h$. Its \emph{sites} are
the $u$ with $\coef{x^u}P>0$, and $\coef{x^u}P$ is the \emph{multiplicity} of the site $u$; the
\emph{site list} of $P$ is the nondecreasing list in which every $u$ occurs $\coef{x^u}P$ times.
There are finitely many realizing polynomials, since their coefficients lie in $\{0,\dots,n\}$ and
their degree is $L$. By \cref{lem:bridge} below, every normalized realization of $D$ is the
multiset of entries of the site list of a realizing polynomial. Put
\begin{equation}\label{eq:bP}
  b_P=(\Dop P)\rev P-P\,\Dop\rev P .
\end{equation}
A polynomial $b$ over a field of characteristic zero is \emph{centered} if $\coef{x^a}b\ne0$
implies $\coef{x^a}h\ne0$, if $\coef{x^a}b=\coef{x^{2L-a}}b$ for $0\le a\le2L$, and if
$\coef{x^0}b=\coef{x^{2L}}b=0$. A centered $b$ has degree less than $2L$ and satisfies
$x^{2L}b(1/x)=b(x)$. The centered polynomials form a vector space.

\paragraph{Residues.} Let $\alpha\in\C$ be a root of $h$ of multiplicity
$e\ge1$ (so $L>0$ and $\alpha\ne0$) and write $h=(x-\alpha)^eh_1$ with $h_1(\alpha)\ne0$. We say that $b\in\C[x]$ \emph{has
residue $\rho\in\C$ at $\alpha$} if
\begin{equation}\label{eq:hasres}
  (x-\alpha)^e\ \text{divides}\ b-\rho\,\frac{x\,h}{x-\alpha}=b-\rho\,x(x-\alpha)^{e-1}h_1 .
\end{equation}
Then $(x-\alpha)^{e-1}$ divides $b$. Conversely, if $b=(x-\alpha)^{e-1}b_1$, then
$b-\rho x(x-\alpha)^{e-1}h_1=(x-\alpha)^{e-1}(b_1-\rho xh_1)$, so $b$ has residue $\rho$ at $\alpha$
exactly for
\[
  \rho=\res_\alpha(b):=\frac{b_1(\alpha)}{\alpha\,h_1(\alpha)} .
\]
In terms of the differential $\omega_b=b(x)\,dx/(x\,h(x))$: since $b/(xh)=b_1/(xh_1\cdot(x-\alpha))$,
$b$ has a residue at $\alpha$ if and only if $\omega_b$ has at most a simple pole at $\alpha$, and
then $\res_\alpha(b)$ is the residue of $\omega_b$ at $\alpha$. Condition~\eqref{eq:hasres} is
linear in the pair $(b,\rho)$: the polynomials that have a residue at $\alpha$ form a subspace of
$\C[x]$, on which $\res_\alpha$ is linear, and $b$ has residue $0$ at $\alpha$ if and only if
$(x-\alpha)^e$ divides $b$. We say that $b$ has \emph{simple real residues} if at every root
$\alpha$ of $h$ it has a residue and $\res_\alpha(b)\in\R$. The centered polynomials in $\Q[x]$ with
simple real residues form a $\Q$-vector space.

If $b\in\C[x]$ has degree less than $2L$ and residue $0$ at every root of $h$, then $b=0$: the
polynomials $(x-\alpha)^{\ord_\alpha h}$, over the distinct roots $\alpha$ of $h$, are pairwise
coprime and all divide $b$, so their product $h/c_L$ divides $b$, and $\deg h=2L>\deg b$.

\subsection{Realizing polynomials}

\begin{lemma}[Realizations as polynomials]\label{lem:bridge}
Let $X$ be a normalized realization of $D$. Then $X$ consists of $n$ natural numbers, counted with
multiplicity, and the polynomial $P_X=\sum_um_ux^u$, where $m_u$ is the multiplicity of $u$ in $X$,
is realizing. Its site list is the nondecreasing list of the points of $X$, each repeated according
to its multiplicity.
\end{lemma}

\begin{proof}
We saw that $X$ consists of natural numbers. List $X$ as $x_1,\dots,x_k$ with repetitions. Then
$N=\binom k2$ and $k\ge1$, so $k=n$. If $\max X>0$, the distance from an occurrence of $\max X$ to
one of $0$ is $\max X$, and all distances are at most $\max X-0$; if $\max X=0$, all distances
are $0$. In both cases $\max X=L$. Thus $P_X$ has nonnegative integer coefficients, $P_X(0)=m_0>0$,
$\deg P_X=L$ and $P_X(1)=k=n$. Moreover $\rev P_X=\sum_jx^{L-x_j}$, and
\[
  P_X\rev P_X=\sum_{i,j=1}^kx^{L+x_i-x_j}=k\,x^L+\sum_{1\le i<j\le k}
  \bigl(x^{L+\abs{x_i-x_j}}+x^{L-\abs{x_i-x_j}}\bigr)=n\,x^L+\sum_{l=1}^N\bigl(x^{L+d_l}+x^{L-d_l}\bigr)
  =h .
\]
The statement on the site list holds by definition.
\end{proof}

We do not need the converse (that the site list of a realizing polynomial lists a normalized
realization), because the algorithm checks its candidates directly.

\begin{lemma}[Properties of realizing polynomials]\label{lem:realizing}
Let $P$ be a realizing polynomial and write $p_u=\coef{x^u}P$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $p_L>0$, the coefficients of $\rev P$ are $\coef{x^v}\rev P=p_{L-v}\ge0$ for $0\le v\le L$,
  and $c_L=p_0p_L$. The coefficients of $h$ are nonnegative and $h(1)=n^2$.
\item $s_0=\sum_up_u^2$.
\item The sites of $P$ and of $\rev P$ lie in $C$.
\item $b_P$ is centered.
\item $b_P+\Dop h=2(\Dop P)\rev P$.
\item If $L=0$, then $P$ is the constant $n$, and its site list consists of $n$ zeros.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The leading coefficient $p_L$ of $P$ is nonzero and nonnegative. The formula for the
coefficients of $\rev P$ is the definition, as $\deg P=L$. Then $c_L=h(0)=P(0)\rev P(0)=p_0p_L$, and
$h(1)=P(1)\rev P(1)=P(1)^2=n^2$.

(b) The coefficient of $x^L$ in $P\rev P=\sum_{u,v}p_up_vx^{L+u-v}$ is $\sum_up_u^2$, and in $h$
it is $s_0$.

(c) Let $p_u>0$ with $0<u<L$. For $c>0$ the coefficient of $x^{L+c}$ in $h$ is the number of
entries of $D$ equal to $c$, and in $P\rev P$ it is $\sum_{s-t=c}p_sp_t$, a sum of nonnegative
terms. The terms $(s,t)=(u,0)$ and $(L,u)$ are positive, so $u\in D$ and $L-u\in D$, and $u\in C$.
The sites of $\rev P$ are the $L-u$ for the sites $u$ of $P$, and $L-C=C$.

(d) Since $\Dop\rev P=\sum_v(L-v)p_vx^{L-v}$,
\[
  b_P=\sum_{u,v}p_up_v\bigl(u-(L-v)\bigr)x^{L+u-v}=\sum_{u,v}p_up_v(u+v-L)\,x^{L+u-v}.
\]
If $\coef{x^a}b_P\ne0$, some pair $(u,v)$ with $p_up_v>0$ has $L+u-v=a$, and then
$\coef{x^a}h=\coef{x^a}{(P\rev P)}\ge p_up_v>0$. Exchanging $u$ and $v$ maps the exponent $a$ to
$2L-a$ and keeps the weight $u+v-L$, so the coefficients at $a$ and $2L-a$ agree. The exponent $0$
forces $(u,v)=(0,L)$ and the exponent $2L$ forces $(u,v)=(L,0)$, both of weight $0$.

(e) $\Dop h=\Dop(P\rev P)=(\Dop P)\rev P+P\,\Dop\rev P$; add $b_P$.

(f) If $L=0$ then $\deg P=0$, so $P=P(1)=n$.
\end{proof}

\subsection{Residues}

\begin{lemma}[Residues]\label{lem:resprops}
Let $\alpha$ be a root of $h$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Conjugation.)} Let $b\in\Q[x]$ have a residue at $\alpha$, let $E\subseteq\C$ be a
  subfield containing $\alpha$, and let $\psi:E\to\C$ be a field homomorphism. Then
  $\res_\alpha(b)\in\Q(\alpha)$, $\psi(\alpha)$ is a root of $h$ of the same multiplicity, $b$ has
  a residue at $\psi(\alpha)$, and $\res_{\psi(\alpha)}(b)=\psi(\res_\alpha(b))$.
\item \textup{(Inversion.)} Let $b\in\C[x]$ have degree at most $2L$ and satisfy
  $x^{2L}b(1/x)=b(x)$. If $b$ has residue $\rho$ at $\alpha$, then it has residue $-\rho$ at
  $1/\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $e$ be the multiplicity of $\alpha$. Division by the monic polynomials
$(x-\alpha)^{e-1}$ and $(x-\alpha)^e$ in $\Q(\alpha)[x]$ gives $b=(x-\alpha)^{e-1}b_1$ and
$h=(x-\alpha)^eh_1$ with $b_1,h_1\in\Q(\alpha)[x]$ and $h_1(\alpha)\ne0$, so
$\res_\alpha(b)=b_1(\alpha)/(\alpha h_1(\alpha))\in\Q(\alpha)$. Apply $\psi$ to the coefficients;
it fixes those of $b$ and $h$, so $b=(x-\psi(\alpha))^{e-1}\psi(b_1)$ and
$h=(x-\psi(\alpha))^e\psi(h_1)$, with $\psi(h_1)(\psi(\alpha))=\psi(h_1(\alpha))\ne0$. Hence
$\psi(\alpha)$ has multiplicity $e$, and
$\res_{\psi(\alpha)}(b)=\psi(b_1(\alpha))/(\psi(\alpha)\psi(h_1(\alpha)))=\psi(\res_\alpha(b))$.

(b) We have $\alpha\ne0$ and $x^{2L}h(1/x)=h(x)$. Let $F(x)=b(x)/(xh(x))$, a rational function.
For $y\ne0$, $F(1/y)=y\,b(1/y)/h(1/y)=y\cdot y^{-2L}b(y)/(y^{-2L}h(y))=y^2F(y)$. Near $\alpha$ we
have $F(x)=\rho/(x-\alpha)+g(x)$ with $g$ holomorphic at $\alpha$, so for $y$ near $1/\alpha$
\[
  F(y)=\frac1{y^2}\Bigl(\frac\rho{1/y-\alpha}+g(1/y)\Bigr)
  =-\frac{\rho}{\alpha y}\cdot\frac1{y-1/\alpha}+\frac{g(1/y)}{y^2},
\]
and $1/(\alpha y)=1+O(y-1/\alpha)$. So $F$ has at most a simple pole at $1/\alpha$ with residue
$-\rho$, which is the claim.
\end{proof}

For a realizing polynomial $P$, \cref{lem:realizing}(e) gives $(b_P+\Dop h)/(2xh)=P'/P$, whose
residue at a root $\alpha$ of $h$ is $\ord_\alpha P$; and $b_P/(xh)=P'/P-(\rev P)'/\rev P$, so $b_P$
has the integer residues $\ord_\alpha P-\ord_\alpha\rev P$. Real residues do not characterize the
polynomials $b_P$, however:

\begin{remark}[Real residues are not enough]\label{rem:example}
Let $D$ be the distance multiset of the multiset $\{0,1,1,1,2\}$, that is, three entries $0$, six
entries $1$ and one entry $2$. Then $n=5$, $L=2$, $h=x^4+6x^3+11x^2+6x+1=P^2$ for
$P=1+3x+x^2=\rev P$, and $P$ is the only realizing polynomial: $p_0p_2=c_L=1$ forces
$p_0=p_2=1$, and then $P(1)=5$ forces $p_1=3$. So $b_P=(\Dop P)P-P\,\Dop P=0$ is the only
polynomial $b_P$. But $b=xP=x+3x^2+x^3$ is centered, and $b/(xh)=1/P$ has simple poles at the
roots $(-3\pm\sqrt5)/2$ of $P$, with the real residues $1/P'(\alpha)=\pm1/\sqrt5$. So real residues do not single out the
rational span of the polynomials $b_P$, and the space $W$ of \cref{sec:span} has to be analyzed
directly.
\end{remark}

\section{A semidefinite system for the residues}\label{sec:lift}

We keep the notation of \cref{sec:poly}. Let $I=C\times C$ and $m=\abs I=\abs C^2$; for
$i=(u,v)\in I$ let $q_i(z,w)=z^uw^v$. For a field $K$ of characteristic zero and a matrix
$G\in K^{I\times I}$ define the polynomials
\begin{align*}
  N_G(z,w)&=\sum_{i=(u,v)\in I}\ \sum_{j=(s,t)\in I}G_{ij}\,z^{u+t}w^{v+s},\\
  J_G(z,w)&=\sum_{i=(u,v)\in I}\ \sum_{j=(s,t)\in I}(u-t)\,G_{ij}\,z^{u+t}w^{v+s},\\
  b_G(z)&=J_G(z,0)=\sum_{i=(u,0)\in I}\ \sum_{j=(0,t)\in I}(u-t)\,G_{ij}\,z^{u+t}.
\end{align*}
Let $\cA=\cA(K)$ be the affine set of symmetric $G\in K^{I\times I}$ with
\begin{equation}\label{eq:system}
  N_G(z,w)=h(z)h(w),\qquad c_L\,J_G(z,w)=b_G(z)\,h(w),\qquad \tr G=s_0^2,\qquad b_G\ \text{centered}.
\end{equation}
All conditions are linear in $G$ with rational coefficients, so a rational matrix lies in
$\cA(\Q)$ if and only if it lies in $\cA(\R)$. We put $\Tz=s_0^2$. Setting $w=0$ in the second
identity gives $c_Lb_G(z)=b_G(z)h(0)$, which holds since $c_L=h(0)$; the factor $c_L$ is there
because the matrix of a realizing polynomial $P$ has $b_G=c_Lb_P$ rather than $b_P$
(\cref{lem:system}).

The pair $(i,j)$ contributes the product $q_i(z,w)\,q_j(w,z)$ to $N_G$; writing $D_z=z\partial_z$,
it contributes $(D_zq_i)(z,w)\,q_j(w,z)-q_i(z,w)\,D_z\bigl(q_j(w,z)\bigr)$ to $J_G$. So if
$G=\sum_\ell r_\ell r_\ell^\top$ with $r_\ell\in K^I$ and $R_\ell=\sum_i(r_\ell)_iq_i$, then
\begin{equation}\label{eq:NJ-squares}
  N_G=\sum_\ell R_\ell(z,w)R_\ell(w,z),\qquad
  J_G=\sum_\ell\Bigl((D_zR_\ell)(z,w)\,R_\ell(w,z)-R_\ell(z,w)\,D_z\bigl(R_\ell(w,z)\bigr)\Bigr).
\end{equation}

\begin{lemma}[The system]\label{lem:system}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is an algorithm that, given $D$, computes in polynomial time a list of rational affine
  equations in the entries of $m\times m$ matrices with the following property. Index $I$ by
  $\{1,\dots,m\}$ through the lexicographic order of $C\times C$. Over every field $K$ of
  characteristic zero, a symmetric $G\in K^{m\times m}$ with $\tr G=\Tz$ satisfies the equations
  if and only if $G\in\cA(K)$.
\item Let $P$ be a realizing polynomial and define $v_P\in\N^I$ by
  $(v_P)_{(u,v)}=\coef{x^u}P\cdot\coef{x^v}\rev P$. Then $v_Pv_P^\top\in\cA(\Q)$,
  $b_{v_Pv_P^\top}=c_Lb_P$, and $\norm{v_P}^2=\Tz$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $E=\{u+t:u,t\in C\}\cup\supp h$, a set of at most $\abs C^2+2N+1$ numbers, each at most
$2L$. Every monomial of $N_G$ and $J_G$ has both exponents in $\{u+t:u,t\in C\}\subseteq E$, every
monomial of $b_G$ has its exponent there, and $\supp h\subseteq E$. Hence the two polynomial
identities of~\eqref{eq:system} hold if and only if, for all $a,b\in E$,
\[
  \coef{z^aw^b}N_G=\coef{x^a}h\cdot\coef{x^b}h,\qquad
  c_L\cdot\coef{z^aw^b}J_G=\coef{z^a}b_G\cdot\coef{x^b}h ,
\]
and $b_G$ is centered if and only if $\coef{z^a}b_G=0$ for $a\in E$ with $\coef{x^a}h=0$,
$\coef{z^a}b_G=\coef{z^{2L-a}}b_G$ for $a\in E$ with $a\le2L$, and $\coef{z^0}b_G=\coef{z^{2L}}b_G=0$
(for $a\notin E$ both sides of the symmetry condition vanish, or the condition is the one at
$2L-a\in E$). Each of these conditions is an equation $\sum_{i,j\in I}\lambda_{ij}G_{ij}=\rho$, where
$\lambda_{ij}$ is an integer determined by the four sites in $i$ and $j$, by $a$, $b$, $c_L$ and
the coefficients of $h$, of absolute value at most $2L(c_L+\max_k\coef{x^k}h)+1$, and $\rho$ is $0$
or a product of two coefficients of $h$. There are $O(\abs E^2)$ equations with
$m^2$ terms each, and all numbers involved have $O(\log(2+L)+\log(2+N))$ bits. Computing $n$, $L$,
$C$ in increasing order, the nonzero coefficients of $h$, $c_L$, $s_0$ and $E$ takes polynomial
time, and so does writing down the equations.

(b) The sites of $P$ and $\rev P$ lie in $C$ (\cref{lem:realizing}(c)), so
$R(z,w)=P(z)\rev P(w)=\sum_i(v_P)_iq_i$. By~\eqref{eq:NJ-squares} with the single vector $v_P$,
\begin{align*}
  N_{v_Pv_P^\top}&=P(z)\rev P(w)\,P(w)\rev P(z)=h(z)h(w),\\
  J_{v_Pv_P^\top}&=(\Dop P)(z)\rev P(w)\,P(w)\rev P(z)-P(z)\rev P(w)\,P(w)\,(\Dop\rev P)(z)
    =b_P(z)\,h(w).
\end{align*}
Hence $b_{v_Pv_P^\top}(z)=J_{v_Pv_P^\top}(z,0)=b_P(z)h(0)=c_Lb_P(z)$, which is centered by
\cref{lem:realizing}(d), and $c_LJ_{v_Pv_P^\top}=c_Lb_P(z)h(w)=b_{v_Pv_P^\top}(z)h(w)$. Finally
$\tr(v_Pv_P^\top)=\norm{v_P}^2=\sum_{u,v}(\coef{x^u}P)^2(\coef{x^v}\rev P)^2=s_0^2$ by
\cref{lem:realizing}(a),(b).
\end{proof}

\begin{lemma}[Real residues]\label{lem:local}
Suppose that $D$ has a realizing polynomial. For every real positive semidefinite $G\in\cA(\R)$,
the polynomial $b_G$ has simple real residues.
\end{lemma}

\begin{proof}
If $L=0$ then $h$ is a nonzero constant, with no roots. Let $L>0$. Write $G=\sum_{\ell}r_\ell r_\ell^\top$ with $r_\ell\in\R^I$ and put
$R_\ell=\sum_i(r_\ell)_iq_i\in\R[z,w]$. By~\eqref{eq:NJ-squares} and~\eqref{eq:system},
\begin{gather}
  \sum_\ell R_\ell(z,w)R_\ell(w,z)=h(z)h(w),\label{eq:loc-id}\\
  c_L\sum_\ell\Bigl((D_zR_\ell)(z,w)R_\ell(w,z)-R_\ell(z,w)D_z\bigl(R_\ell(w,z)\bigr)\Bigr)
  =b_G(z)h(w).
  \label{eq:loc-id2}
\end{gather}
Fix a root $\alpha$ of $h$ of multiplicity $e\ge1$, and write $h=(x-\alpha)^eh_1$; then $\alpha\ne0$
and $h_1(\alpha)\neq0$. We substitute $z=\alpha+s$, $w=\bar\alpha+t$ and work in $\C[s,t]$. Write
\[
  F_\ell(s,t)=R_\ell(\alpha+s,\bar\alpha+t)=\sum_{a,b\ge0}c_\ell(a,b)\,s^at^b,\qquad
  h(\alpha+s)=\sum_{k\ge e}\eta_ks^k,\quad \eta_e=h_1(\alpha)\ne0.
\]
Since $R_\ell$ and $h$ have real coefficients, $R_\ell(\bar\alpha+t,\alpha+s)=\widetilde
F_\ell(s,t):=\sum_{a,b}\overline{c_\ell(a,b)}\,s^bt^a$ and $h(\bar\alpha+t)=\sum_k\bar\eta_kt^k$.
Since $D_z=(\alpha+s)\partial_s$ after the substitution,~\eqref{eq:loc-id} and~\eqref{eq:loc-id2}
become
\begin{gather}
  \sum_\ell F_\ell\widetilde F_\ell=h(\alpha+s)\,h(\bar\alpha+t),\label{eq:loc-norm}\\
  c_L\sum_\ell\Bigl((\alpha+s)(\partial_sF_\ell)\widetilde F_\ell-F_\ell\,(\alpha+s)\partial_s\widetilde
  F_\ell\Bigr)=b_G(\alpha+s)\,h(\bar\alpha+t).\label{eq:loc-deriv}
\end{gather}
In~\eqref{eq:loc-norm}, the term $c_\ell(a,b)s^at^b$ of $F_\ell$ and the term
$\overline{c_\ell(a',b')}s^{b'}t^{a'}$ of $\widetilde F_\ell$ multiply to a monomial at
$(a+b',b+a')$.

\emph{Step 1: every $F_\ell$ vanishes to total order at least $e$.} We show by induction on $d<e$
that $c_\ell(a,b)=0$ for all $\ell$ and $a+b=d$. Assume this for all smaller total degrees. A
product as above with nonzero coefficient lands at $(d,d)$ only if $a+b\ge d$, $a'+b'\ge d$ and
$(a+b)+(a'+b')=2d$, so $a+b=a'+b'=d$, and then $a+b'=d$ gives $(a',b')=(a,b)$. So the coefficient
of $s^dt^d$ on the left of~\eqref{eq:loc-norm} is $\sum_\ell\sum_{a+b=d}\abs{c_\ell(a,b)}^2$. On
the right it is $\eta_d\bar\eta_d=0$, as $d<e$. Hence $c_\ell(a,b)=0$ for $a+b=d$.

\emph{Step 2: the coefficients of $s^kt^e$ in~\eqref{eq:loc-deriv}.} Write $(\alpha+s)\partial_s
=\alpha\partial_s+s\partial_s$. By Step~1, every product on the left of~\eqref{eq:loc-deriv} has
total order at least $2e-1$, and its part of total degree $2e-1$ comes only from the terms of degree
exactly $e$ of $F_\ell$ and $\widetilde F_\ell$, through $\alpha\partial_s$. On the right, the
coefficient of $s^kt^e$ is $\coef{s^k}{b_G(\alpha+s)}\cdot\bar\eta_e$.

For $k<e-1$ the monomial $s^kt^e$ has total degree below $2e-1$, so
$\coef{s^k}{b_G(\alpha+s)}\,\bar\eta_e=0$; as $\eta_e\ne0$, the polynomial $b_G$ vanishes to order
at least $e-1$ at $\alpha$, that is, $b_G=(x-\alpha)^{e-1}b_1$, and $b_G$ has a residue at
$\alpha$.

For $k=e-1$: the term $\alpha a\,c_\ell(a,b)s^{a-1}t^b$ of $\alpha\partial_sF_\ell$ and the term
$\overline{c_\ell(a',b')}s^{b'}t^{a'}$ of $\widetilde F_\ell$, with $a+b=a'+b'=e$, land at
$s^{e-1}t^e$ exactly when $(a',b')=(a,b)$; similarly for $c_\ell(a,b)s^at^b$ and the term
$\alpha b'\,\overline{c_\ell(a',b')}s^{b'-1}t^{a'}$ of $\alpha\partial_s\widetilde F_\ell$. So the
coefficient of $s^{e-1}t^e$ on the left of~\eqref{eq:loc-deriv} is $c_L\alpha\,r$ with
\[
  r=\sum_\ell\sum_{a+b=e}(a-b)\,\abs{c_\ell(a,b)}^2\in\R .
\]
On the right it is $\coef{s^{e-1}}{b_G(\alpha+s)}\cdot\bar\eta_e=b_1(\alpha)\,\overline{h_1(\alpha)}$.
Therefore
\[
  \res_\alpha(b_G)=\frac{b_1(\alpha)}{\alpha\,h_1(\alpha)}
  =\frac{c_L\alpha r}{\alpha\,h_1(\alpha)\overline{h_1(\alpha)}}=\frac{c_Lr}{\abs{h_1(\alpha)}^2}\in\R.
  \qedhere
\]
\end{proof}

Neither the trace condition nor the centering of $b_G$ is used in this proof; the trace condition
excludes $G=0$ in \cref{sec:restrict}, and the centering is needed in \cref{sec:span}.

\section{Restricting a matrix system while preserving integral vectors}\label{sec:restrict}

This section is independent of the previous ones. Let $U\subseteq\R^m$ be a subspace and $\Pi$ the
orthogonal projector onto $U$. A real symmetric $m\times m$ matrix $G$ is \emph{supported on $U$}
if $\Pi G=G$; equivalently $G=\Pi G\Pi$, or $Gx=0$ for every $x\perp U$. Then
$x^\top Gx=(\Pi x)^\top G(\Pi x)$ for all $x$. For a matrix $H$ let $\norm H_1=\sum_{i,j}\abs{H_{ij}}$.

\begin{proposition}[Restriction]\label{prop:restrict}
Let $m$ and $\Tz\ge1$ be natural numbers, and let $\mathcal E$ be a finite list of rational affine
equations in the entries of $m\times m$ matrices. Let $\cA$ be the set of rational symmetric
$m\times m$ matrices $G$ with $\tr G=\Tz$ that satisfy $\mathcal E$, and let
$\Req=\{v\in\Z^m:vv^\top\in\cA\}$. There is an algorithm that runs in time polynomial in $m$,
$\Tz$ and the encoding length of $\mathcal E$ and either reports that $\Req=\emptyset$, or returns
vectors $w_1,\dots,w_k\in\Z^m$ and a rational $G_*\in\cA$ such that, for
$U=\spanQ\{w_1,\dots,w_k\}$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Req\subseteq U$;
\item $G_*$ is supported on $U$;
\item $x^\top G_*x>0$ for every nonzero $x\in U$.
\end{enumerate}
\end{proposition}

We write $\cA(\R)$ for the real solutions of the same conditions. Every $v\in\Req$ has
$\norm v^2=\tr(vv^\top)=\Tz\ge1$, so $v\ne0$. The algorithm uses the constants
\begin{equation}\label{eq:consts}
  S=(m+1)\,2^m(\Tz+1),\quad \delta=\frac1{2\bigl((m+1)S\bigr)^{m+2}},\quad
  a=\frac\delta8,\quad\gamma=\frac\delta{8(1+\Tz)},\quad R_0^2=\Tz+1,
\end{equation}
the ellipsoid method (\cref{lem:ellipsoid}), lattice basis reduction in a rational inner product
(\cref{lem:lll}), exact linear algebra (\cref{lem:linalg}) and a semidefiniteness test that returns a
negative direction (\cref{lem:psdtest}); these are stated in Appendix~\ref{app:tools}.

\subsection{The algorithm}

The state is a list $B=(b_1,\dots,b_d)$ of linearly independent vectors of $\Z^m$, initially the
standard basis, and we write $U=\spanQ B$ (or its real span, as the context requires), $\Pi$ for the
orthogonal projector onto $U$, and also $B$ for the $m\times d$ matrix with columns $b_i$.

\begin{algorithm}[One round]\label{alg:round}
Given the current list $B$:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{Projector.} Compute $\Pi=B(B^\top B)^{-1}B^\top$.
\item \emph{Primal system.} The conditions $G^\top=G$, $\Pi G=G$, $\tr G=\Tz$ and $\mathcal E$ are
  linear equations in the $m^2$ entries of $G$; their solutions form the set
  $\cA_U=\{G\in\cA:G\text{ supported on }U\}$. Compute a chart of them (\cref{lem:linalg}). If
  there is none, stop and report $\Req=\emptyset$. Otherwise the chart is
  $G(t)=G_0+\sum_{l=1}^pt_lA_l$, $t\in\R^p$, where each $t_l$ is an entry of $G(t)$; the $A_l$
  are symmetric, supported on $U$, and of trace $0$. Put $K=1+\sum_l\norm{A_l}_1$.
\item \emph{Primal search.} Run the ellipsoid method (\cref{lem:ellipsoid}) in $\R^p$ with outer
  radius $p\Tz+1$, inner radius $a/(2K)$, and the following oracle for the set
  $K_{\mathrm P}=\{t:G(t)\PSD a\Pi\}$: at a query $c$, test $G(c)-a\Pi$ (\cref{lem:psdtest});
  accept if it is positive semidefinite; otherwise, for the returned $u$ with
  $u^\top(G(c)-a\Pi)u<0$, let $g_l=-u^\top A_lu$, and report that the set is empty if $g=0$ and
  return the cut $g$ otherwise. If the search returns a point $c$, stop and output $B$ and
  $G_*=G(c)$.
\item \emph{Dual search.} The conditions $Y^\top=Y$, $\Pi Y=Y$, $\tr Y=1$ and $\ip Y{A_l}=0$
  ($l\le p$) are linear in $Y$; compute a chart $Y(s)=Y_0+\sum_{l=1}^{p'}s_lQ_l$ of them, and put
  $K'=1+\sum_l\norm{Q_l}_1$. Run the ellipsoid method in $\R^{p'}$ with outer radius $p'+1$, inner
  radius $\min\{\gamma/d,\ \delta/(4(1+\norm{G_0}_1))\}/K'$, and the following oracle for
  $K_{\mathrm D}=\{s:Y(s)\PSD0,\ \ip{Y(s)}{G_0}\le\delta\}$: at a query $c$, if $Y(c)$ is not
  positive semidefinite, cut with $g_l=-u^\top Q_lu$ as before; if it is and
  $\ip{Y(c)}{G_0}>\delta$, cut with $g_l=\ip{Q_l}{G_0}$ (reporting emptiness if $g=0$); otherwise
  accept. Let $Y_*=Y(s_*)$ for the returned point $s_*$ (it exists by \cref{lem:dualball}).
\item \emph{Lattice step.} Apply \cref{lem:lll} to the positive definite rational matrix
  $\Gamma=B^\top(\Id+Y_*/\delta)B$; it returns a unimodular $T\in\Z^{d\times d}$ and the squared
  Gram--Schmidt lengths $g_1,\dots,g_d$ of the columns $w_1,\dots,w_d$ of $\widetilde B=BT$ in the inner
  product $\ip xy_M=x^\top My$, $M=\Id+Y_*/\delta$. Let $k$ be the largest $j$ with $g_j\le R_0^2$
  ($k=0$ if there is none), and replace $B$ by $(w_1,\dots,w_k)$.
\end{enumerate}
\end{algorithm}

The restriction algorithm runs rounds from the standard basis until a round stops. In
the dual search, $Y_*$ satisfies the relaxed dual conditions
\begin{equation}\label{eq:dual}
  Y_*^\top=Y_*,\quad \Pi Y_*=Y_*,\quad \tr Y_*=1,\quad \ip{Y_*}{A_l}=0\ (l\le p),\quad Y_*\PSD0,\quad
  \ip{Y_*}{G_0}\le\delta .
\end{equation}
The \emph{invariant} of the algorithm is: \emph{the vectors of $B$ are linearly independent, and
every $v\in\Req$ is an integer combination of them.} It holds for the standard basis.

\subsection{Correctness}

\begin{lemma}[Separation]\label{lem:separation}
Let $\Pi\ne0$ be the orthogonal projector onto a subspace $U\subseteq\R^m$, let $c\ge0$, and let
$G_0,A_1,\dots,A_p$ be real symmetric matrices supported on $U$. If no $\tau\in\R^p$ satisfies
$G_0+\sum_l\tau_lA_l\PSD c\Pi$, then there is a real symmetric $Y\PSD0$ supported on $U$ with
$\ip Y{A_l}=0$ for all $l$, $\tr Y=1$ and $\ip Y{G_0}\le c$.
\end{lemma}

\begin{proof}
Let $\cS_U$ be the space of real symmetric matrices supported on $U$, with the inner product
$\ip XY=\tr(XY)$. Let $O\subseteq\cS_U$ be the set of $G$ such that $x^\top(G-c\Pi)x>0$ for all
nonzero $x\in U$, and let $\cA_U=\{G_0+\sum_l\tau_lA_l:\tau\in\R^p\}\subseteq\cS_U$. The set $O$ is
convex, open in $\cS_U$ (positivity on the unit sphere of $U$ is an open condition), and nonempty,
as it contains $(c+1)\Pi$. It is disjoint from $\cA_U$: a matrix $G\in O$ satisfies
$x^\top(G-c\Pi)x=(\Pi x)^\top(G-c\Pi)(\Pi x)\ge0$ for all $x$, that is $G\PSD c\Pi$. By the
separation theorem for disjoint convex sets one of which is open \cite[Theorem~3.4(a)]{Rud91},
applied in the finite-dimensional space $\cS_U$, there are a linear functional $\lambda$ on $\cS_U$
and $\theta\in\R$ with $\lambda(G)<\theta\le\lambda(H)$ for all $G\in O$ and $H\in\cA_U$. Write
$\lambda(G)=-\ip{Y_0}G$ with $Y_0\in\cS_U$.

Since $\lambda(G_0)+\tau\lambda(A_l)\ge\theta$ for all $\tau\in\R$, $\ip{Y_0}{A_l}=0$ for every
$l$, and $\ip{Y_0}G>-\theta\ge\ip{Y_0}{G_0}$ for all $G\in O$. For $x\in\R^m$ the matrix
$H=\Pi xx^\top\Pi$ lies in $\cS_U$ and $(c+1)\Pi+\sigma H\in O$ for all $\sigma\ge0$; so
$\ip{Y_0}{(c+1)\Pi}+\sigma\ip{Y_0}H>\ip{Y_0}{G_0}$ for all $\sigma\ge0$, whence
$0\le\ip{Y_0}H=x^\top Y_0x$. So $Y_0\PSD0$, and $Y_0\ne0$ since $\lambda\ne0$ (as $O\ne\emptyset$),
so $\tr Y_0>0$. Finally $(c+\tau)\Pi\in O$ for every $\tau>0$, and $\ip{Y_0}\Pi=\tr Y_0$, so
$(c+\tau)\tr Y_0>\ip{Y_0}{G_0}$; letting $\tau\to0$ gives $\ip{Y_0}{G_0}\le c\tr Y_0$. Take
$Y=Y_0/\tr Y_0$.
\end{proof}

\begin{lemma}[Supported perturbations]\label{lem:perturb}
Let $H_1,\dots,H_q$ be real symmetric matrices supported on $U$ and $u\in\R^q$. Then
$\abs{x^\top(\sum_lu_lH_l)x}\le\norm u_2\bigl(\sum_l\norm{H_l}_1\bigr)\,x^\top\Pi x$ for all
$x\in\R^m$.
\end{lemma}

\begin{proof}
Let $H=\sum_lu_lH_l$, supported on $U$, and $y=\Pi x$. Then $x^\top Hx=y^\top Hy$, and
$\abs{y^\top Hy}\le\sum_{i,j}\abs{H_{ij}}\abs{y_i}\abs{y_j}\le\norm H_1\norm y^2$ with
$\norm H_1\le\max_l\abs{u_l}\sum_l\norm{H_l}_1$ and $\norm y^2=x^\top\Pi x$.
\end{proof}

\begin{lemma}[The primal search]\label{lem:primal}
Assume the invariant, and that the primal system of a round has a chart.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The oracle of the primal search is a valid separation oracle for $K_{\mathrm P}$, and
  $K_{\mathrm P}$ lies in the ball of radius $p\Tz+1$ about the origin.
\item If the search returns $c$, then $G_*=G(c)$ satisfies (ii) and (iii) of
  \cref{prop:restrict}, and $G_*\in\cA$.
\item If the search returns no point, then no $G\in\cA_U(\R)$ satisfies $G\PSD 2a\Pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $u$ be returned at the query $c$ and $t\in K_{\mathrm P}$. Since $u^\top G(t)u$ is affine
in $t$, $u^\top(G(t)-a\Pi)u=u^\top(G(c)-a\Pi)u-g^\top(t-c)$; the left side is nonnegative and the
first term on the right is negative, so $g^\top(t-c)<0$. If $g=0$, then $u^\top(G(t)-a\Pi)u<0$ for
all $t$, and $K_{\mathrm P}=\emptyset$. If $t\in K_{\mathrm P}$, then $G(t)\PSD0$ and
$\tr G(t)=\Tz$, so $\abs{G(t)_{ij}}\le\sqrt{G(t)_{ii}G(t)_{jj}}\le\Tz$; each $t_l$ is an entry of
$G(t)$, so $\norm t_2\le p\Tz$.

(b) $G_*\in\cA_U\subseteq\cA$ is rational and supported on $U$, and for $x\in U$,
$x^\top G_*x\ge a\,x^\top\Pi x=a\norm x^2$.

(c) Suppose $G(\tau)\PSD2a\Pi$ with $\tau\in\R^p$. If $\norm{t-\tau}_2<a/(2K)$, then by
\cref{lem:perturb}, $x^\top G(t)x\ge2a\,x^\top\Pi x-\frac a{2K}(K-1)x^\top\Pi x\ge a\,x^\top\Pi x$,
so the open ball of radius $a/(2K)$ about $\tau$ lies in $K_{\mathrm P}$. By (a) and
\cref{lem:ellipsoid}, the search would then return a point.
\end{proof}

\begin{lemma}[The dual search]\label{lem:dualball}
Assume the invariant, that the primal system of a round has a chart, and that the primal search
returns no point. Then the dual system has a chart, its oracle is a valid separation oracle for
$K_{\mathrm D}$, $K_{\mathrm D}$ lies in the ball of radius $p'+1$ about the origin and contains
an open ball of the inner radius of step~4; so the dual search returns a point $s_*$, and
$Y_*=Y(s_*)$ is rational and satisfies~\eqref{eq:dual}.
\end{lemma}

\begin{proof}
As $\cA_U\ne\emptyset$ and $\Tz\ge1$, $\Pi\ne0$, so $d=\tr\Pi\ge1$. By \cref{lem:primal}(c) and
\cref{lem:separation} with $c=2a$, there is a real $Y$ supported on $U$ with $Y\PSD0$, $\tr Y=1$,
$\ip Y{A_l}=0$ and $\ip Y{G_0}\le2a$. The matrix $\Pi/d$ also satisfies the dual equations, since
$\ip\Pi{A_l}=\tr(\Pi A_l)=\tr A_l=0$; so the dual system is solvable and has a chart, which
parametrizes its real solutions. Let $\sigma$ be the parameter of
$Y(\sigma)=(1-\gamma)Y+(\gamma/d)\Pi$.

The validity of the oracle and the outer radius are as in \cref{lem:primal}(a): for the second
kind of cut, $\ip{Y(s)}{G_0}-\ip{Y(c)}{G_0}=g^\top(s-c)$, and a positive semidefinite $Y(s)$ of
trace $1$ has entries of absolute value at most $1$.

Let $\rho'$ be the inner radius and $\norm{s-\sigma}_2<\rho'$, and put
$E=Y(s)-Y(\sigma)=\sum_l(s_l-\sigma_l)Q_l$, so that
$\norm E_1\le\rho'(K'-1)<\rho'K'=\min\{\gamma/d,\ \delta/(4(1+\norm{G_0}_1))\}$. Since
$(1-\gamma)Y\PSD0$, \cref{lem:perturb} gives
$x^\top Y(s)x\ge(\gamma/d)x^\top\Pi x-\rho'(K'-1)x^\top\Pi x\ge0$. Moreover
$\ip\Pi{G_0}=\tr G_0=\Tz$ as $G_0$ is supported on $U$, and $\abs{\ip E{G_0}}\le\norm E_1\norm{G_0}_1$,
so
\begin{align*}
  \ip{Y(s)}{G_0}&\le(1-\gamma)\max\{0,\ip Y{G_0}\}+\frac\gamma d\Tz+\norm E_1\norm{G_0}_1\\
  &\le2a+\gamma\Tz+\frac{\delta\norm{G_0}_1}{4(1+\norm{G_0}_1)}
  <\frac\delta4+\frac\delta8+\frac\delta4<\delta .
\end{align*}
So the open ball of radius $\rho'$ about $\sigma$ lies in $K_{\mathrm D}$, and by
\cref{lem:ellipsoid} the search returns a point.
\end{proof}

\begin{lemma}[The lattice step]\label{lem:latticestep}
Assume the invariant, and let $Y_*$ satisfy~\eqref{eq:dual}. Then the new list
$(w_1,\dots,w_k)$ of step~5 satisfies the invariant, $\norm{w_j}^2\le S$ for all $j\le k$, and
$k<d$.
\end{lemma}

\begin{proof}
The matrix $M=\Id+Y_*/\delta\PSD\Id$ is positive definite, so $\Gamma$ is positive definite and
\cref{lem:lll} applies: $T$ is unimodular, the columns of $\widetilde B=BT$ are linearly independent and span
the same lattice as $B$, and with $H=T^\top\Gamma T=\widetilde B^\top M\widetilde B$,
\begin{enumerate}[label=(\roman*)]
\item $0<g_i\le2g_{i+1}$;
\item $z_j^2g_j\le z^\top Hz$ for every $z\in\Q^d$ with $z_i=0$ for $i>j$;
\item $H_{ii}\le g_i+\frac14\sum_{j<i}g_j$.
\end{enumerate}

\emph{Retention.} Let $v\in\Req$. By the invariant $v=Bz_0$ with $z_0\in\Z^d$, so $v=\widetilde Bz$ with
$z=T^{-1}z_0\in\Z^d$, and $z\ne0$ since $v\ne0$. Since $vv^\top\in\cA$ and $\Pi v=v$, we have
$vv^\top\in\cA_U$, so $vv^\top=G(t)$ for some $t$; by~\eqref{eq:dual},
$v^\top Y_*v=\ip{Y_*}{vv^\top}=\ip{Y_*}{G_0}+\sum_lt_l\ip{Y_*}{A_l}\le\delta$. Hence
$z^\top Hz=v^\top Mv=\norm v^2+v^\top Y_*v/\delta\le\Tz+1=R_0^2$. If $j$ is the last index with
$z_j\ne0$, then by (ii) $g_j\le z_j^2g_j\le R_0^2$, so $j\le k$ and $v=\sum_{i\le k}z_iw_i$.

\emph{Short vectors.} For $i\le k$, (i) gives $g_i\le2^{k-i}g_k\le2^dR_0^2$, and then (iii) gives
$\norm{w_i}_M^2=H_{ii}\le(1+\frac{i-1}4)2^dR_0^2\le(d+1)2^d(\Tz+1)\le S$. So $\norm{w_i}^2\le S$ and
$w_i^\top Y_*w_i\le\delta S$.

\emph{Properness.} Suppose $k=d$. Then $\widetilde B$ is a basis of $U$, and $\Gamma'=\widetilde B^\top\widetilde B$ is a positive
definite integer matrix, so $\det\Gamma'\ge1$. As $Y_*$ is supported on $U$ and
$\Pi=\widetilde B\Gamma'^{-1}\widetilde B^\top$,
\[
  1=\tr Y_*=\tr(\Pi Y_*)=\tr\bigl(\Gamma'^{-1}Z\bigr),\qquad Z=\widetilde B^\top Y_*\widetilde B\PSD0 .
\]
Multiplying by $\det\Gamma'$ gives $\det\Gamma'=\tr(\adj(\Gamma')Z)\le\sum_{i,j}\abs{\adj(\Gamma')_{ij}}
\abs{Z_{ji}}$. The entries of $\Gamma'$ are bounded by $S$ in absolute value
($\abs{w_i^\top w_j}\le\norm{w_i}\norm{w_j}$), so its cofactors are bounded by
$(d-1)!\,S^{d-1}\le d!\,S^d$. Since $Z\PSD0$, $\abs{Z_{ij}}\le(Z_{ii}+Z_{jj})/2$ and
$\sum_{i,j}\abs{Z_{ij}}\le d\tr Z\le d^2\delta S$. Hence
\[
  1\le\det\Gamma'\le d^2\,d!\,S^{d+1}\delta\le(m+1)^{m+2}S^{m+2}\delta=\frac12,
\]
using $d\le m$, $d^2d!\le d^{d+2}$ and $S\ge1$. This contradiction shows $k<d$.
\end{proof}

\begin{proof}[Proof of \cref{prop:restrict}: correctness]
The invariant holds initially and, by \cref{lem:dualball,lem:latticestep}, after every round that
does not stop, and such a round decreases $d$. A round with $d=0$ stops in step~2, since $\Pi=0$
forces $G=0$, which has trace $0\ne\Tz$. So the algorithm stops within $m+1$ rounds. If it stops
in step~2, then $\Req=\emptyset$: by the invariant, every $v\in\Req$ lies in $U$, so $vv^\top$ is a
solution of the primal system. If it stops in step~3, the output satisfies (i) by the invariant and
(ii), (iii) and $G_*\in\cA$ by \cref{lem:primal}(b).
\end{proof}

\subsection{Running time}

\begin{proof}[Proof of \cref{prop:restrict}: running time]
The number $S$ has $O(m+\log(\Tz+1))$ bits, and $\delta$, $a$, $\gamma$ have
$O(m(m+\log(\Tz+1)))$ bits. By \cref{lem:latticestep}, every list $B$ that occurs consists of at
most $m$ integer vectors with entries of absolute value at most $\sqrt S$. In a round, $\Pi$, the
two charts, $K$, $K'$ and $\norm{G_0}_1$ are computed by exact linear algebra on systems with
$O(m^2)$ unknowns whose coefficients come from $\mathcal E$, $B$ and $\Pi$, so they have polynomial
encoding length (\cref{lem:linalg}); hence so have the radii of the two searches. Their dimensions
are at most $m^2$, and each oracle call is a semidefiniteness test of an $m\times m$ matrix whose
entries are affine in the query with coefficients of polynomial size, which takes polynomial time
in the query length (\cref{lem:psdtest}). So both searches take polynomial time
(\cref{lem:ellipsoid}), and so does the lattice step (\cref{lem:lll}). Since every round is
computed from $\mathcal E$ and the current $B$ alone, and there are at most $m+1$ rounds, the
algorithm runs in polynomial time.
\end{proof}
\section{The span and its good roots}\label{sec:span}

Let $D$ be a list of natural numbers with $L>0$, and let $C$, $h$, $s_0$, $c_L$, $\kappa$, $I$,
$m=\abs C^2$, $\Tz=s_0^2$ and $\cA$ be as in \cref{sec:poly,sec:lift}. Apply \cref{prop:restrict}
to the equations of \cref{lem:system}(a). If it reports $\Req=\emptyset$, then $D$ has no
normalized realization: otherwise \cref{lem:bridge,lem:system}(b) give a realizing $P$ with
$v_P\in\Req$. Suppose that it returns $w_1,\dots,w_k\in\Z^m$, spanning $U$, and $G_*$. Let
$\cA_U(\Q)$ be the set of $G\in\cA(\Q)$ supported on $U$ (with $I$ identified with $\{1,\dots,m\}$
as in \cref{lem:system}(a)), and
\[
  W=\spanQ\{b_G:G\in\cA_U(\Q)\}\subseteq\Q[x].
\]

\begin{proposition}[The span $W$]\label{prop:span}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A basis of $W$, as a list of sparse polynomials, can be computed from $D$, the $w_j$ and
  $G_*$ in polynomial time.
\item $b_P\in W$ for every realizing polynomial $P$.
\item $W\subseteq\spanQ\{b_G:G\in\cA(\Q),\ G\PSD0\}$.
\item If $D$ has a realizing polynomial, then every element of $W$ is centered and has simple real
  residues.
\end{enumerate}
\end{proposition}

\begin{lemma}[Perturbing on the support]\label{lem:psdpert}
Let $G$ be a rational symmetric matrix supported on $U$ with $x^\top Gx>0$ for all nonzero $x\in
U$, and let $H$ be a rational symmetric matrix supported on $U$. Then $G\PSD0$, and $G+tH\PSD0$ for
some rational $t>0$.
\end{lemma}

\begin{proof}
Since $x^\top Gx\ne0$ for nonzero $x\in U$, Gram--Schmidt orthogonalization over $\Q$ for the
bilinear form $(x,y)\mapsto x^\top Gy$ gives a basis $v_1,\dots,v_d$ of $U$ with $v_i^\top Gv_j=0$
for $i\ne j$ and $\gamma_i=v_i^\top Gv_i>0$. For a real combination $x=\sum_ic_iv_i$ we get
$x^\top Gx=\sum_i\gamma_ic_i^2$, so $G$ is positive definite on the real span $U_\R$ of $U$, and by
compactness $\lambda=\min\{x^\top Gx:x\in U_\R,\ \norm x=1\}>0$. Let $\mu=\max\{\abs{x^\top Hx}:
x\in U_\R,\ \norm x=1\}$ and take a rational $t$ with $0<t\le\lambda/(\mu+1)$. For $x\in\R^m$ and
$y=\Pi x\in U_\R$ we have $x^\top(G+tH)x=y^\top(G+tH)y\ge(\lambda-t\mu)\norm y^2\ge0$; the case
$t=0$ gives $G\PSD0$.
\end{proof}

\begin{proof}[Proof of \cref{prop:span}]
(a) Let $\cL$ be the set of rational symmetric $H$ with $\tr H=0$, supported on $U$, that satisfy
the homogeneous parts of the equations of \cref{lem:system}(a). Since $G_*\in\cA_U(\Q)$, we have
$\cA_U(\Q)=G_*+\cL$, and since $G\mapsto b_G$ is linear,
$W=\Q b_{G_*}+\{b_H:H\in\cL\}$. A spanning set $x_1,\dots,x_q$ of $U^\perp=\{x:w_j^\top x=0\ \forall
j\}$ is computed by \cref{lem:linalg}, and $H$ is supported on $U$ if and only if $Hx_i=0$ for all
$i$. So $\cL$ is the solution space of a homogeneous rational linear system in the $m^2$ entries of
$H$, of polynomial size, and \cref{lem:linalg} gives a spanning set $H_1,\dots,H_{q'}$ of it. The
polynomials $b_{G_*},b_{H_1},\dots,b_{H_{q'}}$ are supported on $\{u+t:u,t\in C\}$ and their
coefficients are sums of entries times integers $u-t$; written as vectors on this set of
exponents, a maximal linearly independent subfamily (chosen greedily, \cref{lem:linalg}) is a basis
of $W$.

(b) Let $P$ be realizing. By \cref{lem:system}(b), $v_P\in\Req$, so $v_P\in U$ by
\cref{prop:restrict}(i), hence $\Pi v_Pv_P^\top=v_Pv_P^\top$: the matrix $v_Pv_P^\top$ lies in
$\cA_U(\Q)$, and $c_Lb_P=b_{v_Pv_P^\top}\in W$. As $c_L\ge1$, $b_P\in W$.

(c) By \cref{prop:restrict}(ii),(iii) and \cref{lem:psdpert}, $G_*\PSD0$, and for each $H\in\cL$
there is a rational $t>0$ with $G_*+tH\PSD0$; then $G_*+tH\in\cA(\Q)$ and
$b_H=(b_{G_*+tH}-b_{G_*})/t$. So every generator of $W$ lies in the right side.

(d) Let $G\in\cA(\Q)$ with $G\PSD0$. Then $b_G\in\Q[x]$ is centered, by the definition of $\cA$,
and has simple real residues by \cref{lem:local} applied to $G$ as a real matrix. The centered
polynomials in $\Q[x]$ with simple real residues form a $\Q$-vector space (\cref{sec:poly}), so by
(c) it contains $W$.
\end{proof}

\subsection{Nonreciprocal factors over totally real fields}

For a nonzero $f\in K[x]$, $K$ a field, let $\norm f=\sum_k(\coef{x^k}f)^2$ be the sum of the
squares of its coefficients (for $K\subseteq\R$). If $K$ has characteristic zero, $f$ factors in
$K[x]$ as a constant times a product of monic irreducible polynomials, uniquely up to order; when
$f(0)\ne0$, none of these factors vanishes at $0$, and we count those that are not reciprocal, with
multiplicity.

\begin{theorem}[Nonreciprocal factors]\label{thm:factorbound}
Let $K\subseteq\C$ be a totally real number field and $f\in\Z[x]$ with $f(x)>0$ for all real
$x\ge0$, and let $r$ be the number of irreducible factors of $f$ in $K[x]$ that are not reciprocal,
counted with multiplicity. Then
\[
  (5/4)^r\le\norm f .
\]
\end{theorem}

The bound does not depend on $K$, and for us this is essential: the field will be generated by
residues, and we have no control over its degree. For $K=\Q$, Smyth's theorem on the Mahler measure
of nonreciprocal polynomials gives a bound of this kind, which Lemke, Skiena and Smith use to count
homometric sets~\cite[proof of Theorem~2.11]{LSS02}, and Schinzel's Theorem~3$'$~\cite{Sch75}
extends it to totally real fields with the larger base $(1+\sqrt5)/2$ in place of $5/4$ (and
$\norm f/C(f)^2$ in place of $\norm f$, where $C(f)$ is the greatest common divisor of the
coefficients). The weaker base suffices for us, since the proof of \cref{prop:goodroots} counts
every factor twice; and the proof below is elementary. It compares the polynomials obtained from $f$
by reversing some of its nonreciprocal factors: they all have the same sum of squares of
coefficients, and a Fourier expansion over the choices of reversal, together with the fact that a
nonzero algebraic integer has norm at least $1$, bounds that sum from below.

\begin{proof}[Proof of \cref{thm:factorbound}]
Let $d=[K:\Q]$. As $K$ is totally real, every embedding $\sigma:K\to\C$ takes real values; we apply
$\sigma$ to polynomials coefficientwise, and $\norm{\sigma p}$ is then defined for $p\in K[x]$.

\emph{Step 1: reversing factors.} Write $f=HF_1\cdots F_r$ in $K[x]$, where $F_1,\dots,F_r$ are the
monic irreducible factors that are not reciprocal, with multiplicity, and $H$ is the leading
coefficient of $f$ times the product of the reciprocal ones. Since $f(0)\ne0$, $F_i(0)\ne0$, so
$\rev F_i$ has the degree of $F_i$, constant term $1$, and $\rev{(\rev F_i)}=F_i$; and $\rev
F_i\ne F_i$. For $y\in\{1,-1\}^r$ let $F_i^{(1)}=F_i$, $F_i^{(-1)}=\rev F_i$ and
\[
  Q_y=H\prod_{i=1}^rF_i^{(y_i)} .
\]
Reversal is multiplicative, so $Q_y\rev Q_y=H\rev H\prod_iF_i\rev F_i=f\rev f$, and $\deg Q_y=\deg
f=:N$. The coefficient of $x^N$ in $Q_y\rev Q_y$ is $\sum_k(\coef{x^k}Q_y)^2$, as $\coef{x^j}\rev
Q_y=\coef{x^{N-j}}Q_y$, and in $f\rev f$ it is $\norm f$. Applying an embedding $\sigma$,
\begin{equation}\label{eq:orient}
  \norm{\sigma Q_y}=\norm f\qquad\text{for all $y$ and $\sigma$.}
\end{equation}

\emph{Step 2: integrality.} Every coefficient of every $Q_y$ lies in the ring of integers $\mathcal O_K$.
We use Kronecker's theorem: if $g,g'\in K[x]$ and the coefficients of $gg'$ lie in $\mathcal O_K$,
then so does every product of a coefficient of $g$ with a coefficient of $g'$. Indeed, take nonzero
$\beta,\beta'\in\mathcal O_K$ with $G=\beta g$ and $G'=\beta'g'$ in $\mathcal O_K[x]$; by Gauss's
lemma for the Dedekind domain $\mathcal O_K$, the ideal generated by the products of a coefficient of
$G$ with one of $G'$ is the ideal generated by the coefficients of $GG'=\beta\beta'gg'$, which is
contained in $\beta\beta'\mathcal O_K$. Apply this to $g=Q_y$ and $g'=\rev Q_y$, whose product
$f\rev f$ has integer coefficients: as $\coef{x^{N-k}}\rev Q_y=\coef{x^k}Q_y$, the square of each
coefficient of $Q_y$ is an algebraic integer, and hence so is the coefficient.

\emph{Step 3: signs.} For every embedding $\sigma$, $\sigma F_i$ is a monic real polynomial that
divides $f$ in $\R[x]$; as $f$ has no root in $[0,\infty)$, neither has $\sigma F_i$, which is
therefore positive on $[0,\infty)$. In particular $\sigma(F_i(0))>0$.

\emph{Step 4: the Fourier expansion.} Let $P_i=F_i+\rev F_i$ and $M_i=F_i-\rev F_i\ne0$, and for
$A\subseteq\{1,\dots,r\}$ let
\[
  R_A=H\prod_{i\in A}M_i\prod_{i\notin A}P_i .
\]
For every $\sigma$, $p\mapsto\norm{\sigma p}$ satisfies the parallelogram law, so for every $i$
and every $T\in K[x]$,
\[
  \norm{\sigma(TP_i)}+\norm{\sigma(TM_i)}=2\norm{\sigma(TF_i)}+2\norm{\sigma(T\rev F_i)} .
\]
Applying this to the indices one after the other gives
$\sum_A\norm{\sigma R_A}=2^r\sum_y\norm{\sigma Q_y}$ (this is the orthogonality of the characters
$y\mapsto\prod_{i\in A}y_i$ on $\{1,-1\}^r$), and with~\eqref{eq:orient},
\begin{equation}\label{eq:parseval}
  \sum_A\norm{\sigma R_A}=4^r\norm f\qquad\text{for every $\sigma$.}
\end{equation}

\emph{Step 5: one coefficient of each $R_A$.} Fix $A$, let $T_A=H\prod_{i\in A}M_i\ne0$, and let
$t$ be its lowest nonzero coefficient, at $x^\ell$. As $P_i(0)=F_i(0)+1$, the coefficient of
$x^\ell$ in $R_A$ is
\[
  \rho_A=t\prod_{i\notin A}\bigl(F_i(0)+1\bigr).
\]
Expanding the $M_i$, the polynomials $B_+=T_A\prod_{i\notin A}F_i$ and
$B_-=T_A\prod_{i\notin A}\rev F_i$ are sums of $2^{\abs A}$ polynomials $\pm Q_y$, so their
coefficients lie in $\mathcal O_K$ by Step~2; their coefficients at $x^\ell$ are
$t\prod_{i\notin A}F_i(0)$ and $t$, as $\rev F_i(0)=1$. So $c=t^2\prod_{i\notin A}F_i(0)$ is a
nonzero element of $\mathcal O_K$, and $\sigma(c)>0$ for every $\sigma$ by Step~3. Hence
$\prod_\sigma\sigma(c)=\abs{N_{K/\Q}(c)}\ge1$, and $\sum_\sigma\sigma(c)\ge d$ by the inequality of
arithmetic and geometric means. Since $(v+1)^2\ge4v$ for $v\ge0$,
\[
  \sigma(\rho_A)^2=\sigma(t)^2\prod_{i\notin A}\bigl(\sigma(F_i(0))+1\bigr)^2
  \ge4^{r-\abs A}\sigma(c),\qquad\text{so}\qquad\sum_\sigma\sigma(\rho_A)^2\ge4^{r-\abs A}d .
\]

\emph{Step 6: conclusion.} Summing~\eqref{eq:parseval} over the $d$ embeddings and keeping only the
coefficient $\rho_A$ of each $R_A$,
\[
  d\,4^r\norm f=\sum_A\sum_\sigma\norm{\sigma R_A}\ge\sum_A\sum_\sigma\sigma(\rho_A)^2
  \ge d\sum_A4^{r-\abs A}=d\,5^r .
\]
So $(5/4)^r\le\norm f$.
\end{proof}

\subsection{Good roots}

\begin{proposition}[Good roots]\label{prop:goodroots}
Suppose that $D$ has a realizing polynomial. Let $V\subseteq\Q[x]$ be a subspace of finite
dimension $d$ whose elements are centered and have simple real residues, and let
$\varphi_1,\dots,\varphi_d$ be a basis of $V$. Then $d\le\kappa$, and there are roots
$\alpha_1,\dots,\alpha_d$ of $h$, of multiplicities $e_1,\dots,e_d$, such that
$e_1+\dots+e_d\le\kappa$ and the $d\times d$ matrix $\bigl(\res_{\alpha_i}(\varphi_j)\bigr)_{i,j}$
is invertible.
\end{proposition}

We call such $\alpha_1,\dots,\alpha_d$ \emph{good roots} for $\varphi_1,\dots,\varphi_d$. They exist
for one basis of $V$ if and only if they exist for every basis, since a change of basis multiplies
the matrix of residues by an invertible matrix on the right. In the proof we use two standard
facts: if $K\subseteq\C$ is a number field and $\alpha\in\C$ is algebraic, every embedding of $K$
into $\C$ extends to an embedding of $K(\alpha)$ into $\C$ \cite[Appendix~B, Theorem~50]{Mar18};
and if $\alpha,\alpha'$ are roots of the same irreducible polynomial $F$ over $K$, there is an
embedding of $K(\alpha)$ into $\C$ that is the identity on $K$ and maps $\alpha$ to $\alpha'$, as
$K(\alpha)\cong K[x]/(F)$.

\begin{proof}[Proof of \cref{prop:goodroots}]
Let $P$ be a realizing polynomial. Recall that $h$ has degree $2L$ and $h(0)=c_L\ne0$, so that the
roots of $h$ are nonzero, and that $x^{2L}h(1/x)=h(x)$ (\cref{sec:poly}). Each $\varphi_j$ is
centered, so $x^{2L}\varphi_j(1/x)=\varphi_j(x)$ and $\deg\varphi_j<2L$. For a root $\alpha$ of $h$
let $r(\alpha)=(\res_\alpha(\varphi_1),\dots,\res_\alpha(\varphi_d))\in\C^d$ be its \emph{residue
vector}.

\emph{Step 1: the residue field.} Let $K\subseteq\C$ be the field generated by the residues
$\res_\alpha(\varphi_j)$ over all $j$ and all roots $\alpha$ of $h$. Each residue lies in
$\Q(\alpha)$ by \cref{lem:resprops}(a) and is algebraic, and there are finitely many, so $K$ is a
number field. It is totally real: let $\sigma:K\to\C$ be an embedding and $\alpha$ a root of $h$,
and extend $\sigma$ to an embedding $\psi$ of $K(\alpha)$. By \cref{lem:resprops}(a),
$\sigma(\res_\alpha(\varphi_j))=\psi(\res_\alpha(\varphi_j))=\res_{\psi(\alpha)}(\varphi_j)$, which is
real since $\psi(\alpha)$ is a root of $h$. So $\sigma$ maps the generators of $K$, hence $K$, into
$\R$.

\emph{Step 2: conjugate roots.} Let $\alpha,\alpha'$ be roots of $h$ with the same minimal
polynomial over $K$. Take an embedding $\psi$ of $K(\alpha)$ into $\C$ that is the identity on $K$
and maps $\alpha$ to $\alpha'$. As $\res_\alpha(\varphi_j)\in K$, \cref{lem:resprops}(a) gives
$\res_{\alpha'}(\varphi_j)=\psi(\res_\alpha(\varphi_j))=\res_\alpha(\varphi_j)$ for every $j$, that
is, $r(\alpha')=r(\alpha)$.

\emph{Step 3: reciprocal roots.} Call a root $\alpha$ of $h$ \emph{reciprocal} if its minimal
polynomial $F$ over $K$ is reciprocal (note $F(0)\ne0$, as $F$ divides $h$). Then $r(\alpha)=0$.
Indeed, $\rev F=cF$ with $c\in K$, so $F(1/\alpha)=\alpha^{-\deg F}\rev F(\alpha)=0$. Thus $1/\alpha$
is a root of $h$ whose minimal polynomial over $K$ is also $F$, and Step~2 gives
$r(1/\alpha)=r(\alpha)$, while \cref{lem:resprops}(b), applied to the centered $\varphi_j$, gives
$r(1/\alpha)=-r(\alpha)$.

\emph{Step 4: the nonreciprocal roots span.} We claim that the residue vectors $r(\alpha)$ of the
nonreciprocal roots $\alpha$ of $h$ span $\C^d$. Otherwise there is a nonzero $c\in\C^d$ with
$\sum_jc_j\res_\alpha(\varphi_j)=0$ for every nonreciprocal root $\alpha$. By linearity,
$b=\sum_jc_j\varphi_j\in\C[x]$ has residue $0$ at every nonreciprocal root, and by Step~3 at every
reciprocal root. As $\deg b<2L$, $b=0$ (\cref{sec:poly}). But the $\varphi_j$ are linearly
independent over $\Q$, hence over $\C$ (the rank of their rational coefficient matrix does not
depend on the field), so $c=0$, a contradiction.

\emph{Step 5: the choice of the roots.} By Step~4 there are nonreciprocal roots
$\alpha_1,\dots,\alpha_d$ of $h$ whose residue vectors form a basis of $\C^d$; then the matrix
$(\res_{\alpha_i}(\varphi_j))_{i,j}$ is invertible. Let $F_i$ be the minimal polynomial of
$\alpha_i$ over $K$; it is not reciprocal.

\emph{Step 6: the inverse roots.} As $x^{2L}h(1/x)=h(x)$, each $1/\alpha_i$ is a root of $h$ of
the same multiplicity as $\alpha_i$, and $r(1/\alpha_i)=-r(\alpha_i)$ by
\cref{lem:resprops}(b). Let $F_i'$ be the minimal polynomial of $1/\alpha_i$ over $K$. It is not
reciprocal, since otherwise $r(1/\alpha_i)=0$ by Step~3, and then $r(\alpha_i)=0$. The $2d$
polynomials $F_1,\dots,F_d,F_1',\dots,F_d'$ are distinct: by Step~2, $F_i=F_k$ or $F_i'=F_k'$ with
$i\ne k$ would give $r(\alpha_i)=r(\alpha_k)$, and $F_i=F_k'$ would give $r(\alpha_i)=-r(\alpha_k)$
(also for $i=k$), and the vectors $r(\alpha_1),\dots,r(\alpha_d)$ are linearly independent.

\emph{Step 7: multiplicities.} Write $h=c_L\prod_FF^{\mu_F}$ in $K[x]$, over the monic irreducible
factors $F$ of $h$. Each $F$ is separable, as $K$ has characteristic zero, and distinct monic
irreducible polynomials have no common root; so the multiplicity $e_i$ of $\alpha_i$ as a root of
$h$ is $\mu_{F_i}$, and by Step~6 it is also $\mu_{F_i'}$. Since the $2d$ polynomials of Step~6
are distinct and not reciprocal, $2(e_1+\dots+e_d)\le r$, where $r=\sum_F\mu_F$ over the
nonreciprocal $F$ is the number of irreducible factors of $h$ in $K[x]$ that are not reciprocal,
counted with multiplicity. Also $d\le e_1+\dots+e_d$, as every $e_i\ge1$.

\emph{Step 8: the bound.} The coefficients of $h$ are nonnegative, with sum $h(1)=n^2$ and
$h(0)=c_L>0$ (\cref{lem:realizing}(a)), so $h(x)>0$ for $x\ge0$ and $\norm h\le h(1)^2=n^4$. By
\cref{thm:factorbound} for $f=h$ and the totally real field $K$, $(5/4)^r\le n^4$, that is,
$r\log(5/4)\le4\log n$. Since $(5/4)^4>2$, $\log(5/4)>\frac14\log2$, so $r\le16\log_2n$ and
$e_1+\dots+e_d\le8\log_2n<\kappa$.
\end{proof}

Neither the field $K$ nor the roots $\alpha_i$ are computed: the algorithm only uses the existence
of good roots, in the proof that the decoder of the next section finds every realization.

\section{Decoding the multiplicities}\label{sec:decode}

Throughout this section $D$ is a list of natural numbers with $L>0$, with the notation of
\cref{sec:poly}, and $\varphi_1,\dots,\varphi_d\in\Q[x]$ are polynomials, given by their nonzero
coefficients; $W$ is their span, and $E$ is the set of exponents at which some $\varphi_j$ has a
nonzero coefficient. We show how to find every realizing polynomial $P$ with $b_P\in W$ when there
are good roots for $\varphi_1,\dots,\varphi_d$ (which forces the $\varphi_j$ to be linearly
independent).

\paragraph{The identities.} We regard $t=(t_1,\dots,t_d)$ and $p=(p_u)_{u\in C}$ as
indeterminates and put
\[
  b(t)=\sum_{j=1}^dt_j\varphi_j,\qquad a(t)=\frac{\Dop h+b(t)}2,\qquad P_p=\sum_{u\in C}p_ux^u,\qquad
  \rev P_p=\sum_{u\in C}p_ux^{L-u},
\]
polynomials in $x$ with coefficients in $\Q[t,p]$, and
\begin{equation}\label{eq:PhiPsi}
  \Phi=h\,\Dop P_p-a(t)\,P_p,\qquad \Psi=P_p\rev P_p-h .
\end{equation}
Every coefficient $\coef{x^l}\Phi$ is a polynomial of degree at most $1$ in $t$ and homogeneous of
degree $1$ in $p$, and every $\coef{x^l}\Psi$ is free of $t$ and of degree at most $2$ in $p$. The
coefficients can be nonzero only for $l$ in the finite sets $E_\Phi=(\supp h\cup E)+C$ and
$E_\Psi=(C+C)\cup\supp h$, respectively. Let $\cG$ be the finite list of the polynomials
\begin{equation}\label{eq:rows}
  t^\beta\coef{x^l}\Psi\quad(\abs\beta\le\kappa+1,\ l\in E_\Psi),\qquad
  t^\beta p_u\coef{x^l}\Phi\quad(\abs\beta\le\kappa,\ u\in C,\ l\in E_\Phi),
\end{equation}
where $t^\beta=t_1^{\beta_1}\cdots t_d^{\beta_d}$ and $\abs\beta=\beta_1+\dots+\beta_d$. All of them
have degree at most $\kappa+1$ in $t$. For a field $K\supseteq\Q$ let
\[
  \cI_K=\spanop_K\cG\cap K[t]
\]
be the space of $K$-linear combinations of the elements of $\cG$ that do not involve $p$, and
$\cI=\cI_\Q$.

For a realizing polynomial $P$ with $b_P\in W$, let $t_P\in\Q^d$ be a vector with $b(t_P)=b_P$, and
$p_P=(\coef{x^u}P)_{u\in C}$. Put $H=L\,h(1)=L(n+2N)$.

\begin{lemma}[Genuine points]\label{lem:genuine}
Let $P$ be a realizing polynomial with $b_P\in W$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The coefficients of $b_P$ are integers of absolute value at most $H$, and they vanish outside
  $E$.
\item $P_{p_P}=P$, and all coefficients of $\Phi$ and $\Psi$ vanish at $(t,p)=(t_P,p_P)$. Hence
  every element of $\cI$ vanishes at $t_P$.
\item Let $a=(\Dop h+b_P)/2$. The only $p\in\Q^C$ with $h\,\Dop P_p=aP_p$ and
  $\sum_{u\in C}p_u=n$ is $p=p_P$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As in the proof of \cref{lem:realizing}(d), $b_P=\sum_{u,v}p_up_v(u+v-L)x^{L+u-v}$ with
$p_u=\coef{x^u}P$. So its coefficients are integers, and since $\abs{u+v-L}\le L$ for $0\le u,v\le
L$, they have absolute value at most $L\sum_{u,v}p_up_v=LP(1)\rev P(1)=L\,h(1)$. As $b_P\in W$, they
vanish outside $E$.

(b) The sites of $P$ lie in $C$ (\cref{lem:realizing}(c)), so $P_{p_P}=P$ and $\rev P_{p_P}=\rev P$.
As $b(t_P)=b_P$, \cref{lem:realizing}(e) gives $a(t_P)=(\Dop P)\rev P$, and then
$\Phi(t_P,p_P)=h\,\Dop P-(\Dop P)\rev PP=0$ and $\Psi(p_P)=P\rev P-h=0$. Every element of $\cG$
vanishes at $(t_P,p_P)$, and so does every element of $\cI$; as these do not involve $p$, they
vanish at $t_P$.

(c) By (b), $p_P$ is such a vector. Let $p$ be another one and $Q=P_p$. Then $h\,\Dop Q=aQ$ and
$h\,\Dop P=aP$, so $h\,(P\,\Dop Q-Q\,\Dop P)=0$, and $P\,Q'-Q\,P'=0$ as $h\ne0$. So $(Q/P)'=0$ in
$\Q(x)$, and $Q=cP$ for some $c\in\Q$. Evaluating at $1$ gives $n=cn$, so $c=1$ and $p=p_P$.
\end{proof}

\paragraph{Residues of $a(t)$.} Suppose that every element of $W$ has simple real residues. Let
$\alpha$ be a root of $h$ of multiplicity $e$. Since $\Dop h=xh'$ and
$h'/h=\sum_\zeta\ord_\zeta h/(x-\zeta)$, the sum over the distinct roots $\zeta$ of $h$, the
polynomial $\Dop h$ has residue $e$ at $\alpha$. By linearity, for every $t\in\C^d$ the polynomial
$a(t)$ has the residue
\begin{equation}\label{eq:u0}
  u_\alpha(t)=\frac{e+\res_\alpha(b(t))}2=\frac e2+\frac12\sum_{j=1}^dt_j\res_\alpha(\varphi_j)
\end{equation}
at $\alpha$, an affine function of $t$. For a realizing $P$ with $b_P\in W$, $a(t_P)/(xh)=P'/P$,
so $u_\alpha(t_P)=\ord_\alpha P\in\{0,1,\dots,e\}$, as $P$ divides $h$. So the polynomial
$\prod_{k=0}^e(u_\alpha(t)-k)$ vanishes at every $t_P$. The point of the next lemma is that its
multiples lie in $\cI_\C$, which is defined from the sparse data without reference to $\alpha$.

\begin{lemma}[Local relations]\label{lem:localrel}
Suppose that every element of $W$ has simple real residues. Let $\alpha$ be a root of $h$ of
multiplicity $e$, and $V_\alpha(t)=\prod_{k=0}^{e}(u_\alpha(t)-k)$.
Then $qV_\alpha\in\cI_\C$ for every $q\in\C[t]$ of degree at most $\kappa-e$.
\end{lemma}

\begin{proof}
We expand around $\alpha$ in the variable $s=x-\alpha$. For a polynomial $F$ in $x$ with
coefficients in $\C[t,p]$, the coefficient $\coef{s^k}{F(\alpha+s)}=\sum_l\binom lk\alpha^{l-k}
\coef{x^l}F$ is a $\C$-linear combination of the coefficients of $F$.

Write $h=(x-\alpha)^eh_1$ with $h_1(\alpha)\ne0$; recall that $\alpha\ne0$. If $g\in\C[x]$ has a
residue at $\alpha$, then $g=(x-\alpha)^{e-1}g_1$, and
\[
  \frac{s\,g(\alpha+s)}{(\alpha+s)\,h(\alpha+s)}=\frac{g_1(\alpha+s)}{(\alpha+s)\,h_1(\alpha+s)}
\]
is a power series in $s$, linear in $g$, with constant term $\res_\alpha(g)$. Applying this to
$\Dop h$ and to the elements of $W$, we get a power series
\[
  u(s,t)=\frac{s\,a(t)(\alpha+s)}{(\alpha+s)\,h(\alpha+s)}=\sum_{k\ge0}u_k(t)\,s^k,
\]
whose coefficients $u_k\in\C[t]$ have degree at most $1$, and $u_0=u_\alpha$. Write
$P_p(\alpha+s)=\sum_jP_js^j$ and $\rev P_p(\alpha+s)=\sum_j\rev P_js^j$, where the $P_j$ and $\rev P_j$
are $\C$-linear forms in $p$, and $h(\alpha+s)=\sum_{k\ge e}\eta_ks^k$ with $\eta_e=h_1(\alpha)\ne0$.

\emph{Step 1: the identity $\Phi=0$ at $\alpha$.} The Laurent series
$\rho(s)=s/((\alpha+s)h(\alpha+s))$ has a pole of order $e-1$ at $s=0$. In
$\C[t,p]((s))$,
\[
  \rho(s)\,\Phi(\alpha+s)=\rho(s)h(\alpha+s)\,(\alpha+s)P_p'(\alpha+s)-u(s,t)\,P_p(\alpha+s)
  =s\,\partial_s\bigl(P_p(\alpha+s)\bigr)-u(s,t)\,P_p(\alpha+s),
\]
since $(\Dop P_p)(x)=xP_p'(x)$. The coefficient of $s^j$ on the right is
$(j-u_0)P_j-\sum_{i<j}u_{j-i}P_i$. On the left it is a $\C$-linear combination of finitely many
$\coef{s^k}{\Phi(\alpha+s)}$, $k\le j+e-1$, hence of the coefficients of $\Phi$. So, for every
$j\ge0$,
\begin{equation}\label{eq:loc-F}
  (j-u_0)P_j-\sum_{i<j}u_{j-i}P_i\ \in\ \spanop_\C\{\coef{x^l}\Phi:l\in E_\Phi\}.
\end{equation}

\emph{Step 2: induction.} Let $\cS_j=\spanop_\C\{t^\beta\coef{x^l}\Phi:\abs\beta\le j,\ l\in E_\Phi\}$
and $V_j=\prod_{k=0}^{j}(u_0-k)$, a polynomial of degree at most $j+1$. We show $V_jP_j\in\cS_j$ by
induction on $j$. For $j=0$, \eqref{eq:loc-F} says that $-u_0P_0\in\cS_0$, and $V_0P_0=u_0P_0$. Let
$j\ge1$. Multiplying~\eqref{eq:loc-F} by $-V_{j-1}$, which has degree at most $j$, gives
\[
  V_jP_j+\sum_{i<j}u_{j-i}\,\frac{V_{j-1}}{V_i}\,V_iP_i\ \in\ \cS_j ,
\]
where $V_{j-1}/V_i=\prod_{k=i+1}^{j-1}(u_0-k)$ has degree at most $j-1-i$. By induction
$V_iP_i\in\cS_i$, and multiplying an element of $\cS_i$ by the polynomial $u_{j-i}V_{j-1}/V_i$ of
degree at most $j-i$ gives an element of $\cS_j$. Hence $V_jP_j\in\cS_j$.

\emph{Step 3: the identity $\Psi=0$ at $\alpha$.} The coefficient of $s^e$ in $\Psi(\alpha+s)$ is
$\sum_{j=0}^eP_j\rev P_{e-j}-\eta_e$, and it is a $\C$-linear combination of the coefficients of
$\Psi$. Multiplying by $V_e=V_\alpha$,
\[
  \eta_eV_\alpha=\sum_{j=0}^e\frac{V_e}{V_j}\,(V_jP_j)\,\rev P_{e-j}
  -V_\alpha\cdot\coef{s^e}{\Psi(\alpha+s)} .
\]
In the first sum, $V_e/V_j$ has degree at most $e-j$, so $(V_e/V_j)V_jP_j\in\cS_e$ by Step~2, and
multiplying by the linear form $\rev P_{e-j}$ in $p$ gives a combination of the
$t^\beta p_u\coef{x^l}\Phi$ with $\abs\beta\le e$. The last term is a combination of the
$t^\beta\coef{x^l}\Psi$ with $\abs\beta\le e+1$. Multiplying by $q/\eta_e$, with $\deg q\le\kappa-e$,
shows that $qV_\alpha$ is a $\C$-linear combination of elements of $\cG$. It does not involve $p$,
so $qV_\alpha\in\cI_\C$.
\end{proof}

\begin{lemma}[Reductions]\label{lem:reduce}
Suppose that every element of $W$ has simple real residues and that there are good roots
$\alpha_1,\dots,\alpha_d$ for $\varphi_1,\dots,\varphi_d$, of multiplicities $e_1,\dots,e_d$ with
$e_1+\dots+e_d\le\kappa$. Then for every monomial $t^\gamma$ with $\abs\gamma=\kappa+1$ there are a
polynomial $R_\gamma\in\Q[t]$ of degree at most $\kappa$ and a rational linear combination $g$ of
the elements of $\cG$ with $t^\gamma=R_\gamma+g$. For any such $R_\gamma$ and $g$, $g\in\cI$.
\end{lemma}

\begin{proof}
The last claim holds since $g=t^\gamma-R_\gamma$ does not involve $p$. For the first, we show that
every $f\in\C[t]$ of degree at most $\kappa+1$ is the sum of a polynomial of degree at most $\kappa$
and an element of $\cI_\C$. Put $u_i=u_{\alpha_i}$. By~\eqref{eq:u0}, the linear part of $u_i$ is
$\frac12\sum_jt_j\res_{\alpha_i}(\varphi_j)$, and the matrix $(\res_{\alpha_i}(\varphi_j))_{i,j}$ is
invertible; so $t\mapsto(u_1(t),\dots,u_d(t))$ is an invertible affine change of variables, and $f$
is a linear combination of the products $u^\mu=u_1^{\mu_1}\cdots u_d^{\mu_d}$ with
$\abs\mu\le\kappa+1$. Those with $\abs\mu\le\kappa$ have degree at most $\kappa$. If
$\abs\mu=\kappa+1$, then, since $\abs\mu>\kappa\ge e_1+\dots+e_d$, some $i$ has $\mu_i\ge e_i+1$. Let
$q=u^\mu/u_i^{e_i+1}$, of degree $\kappa-e_i$. Then
$u^\mu=qV_{\alpha_i}+q\,(u_i^{e_i+1}-V_{\alpha_i})$, where $qV_{\alpha_i}\in\cI_\C$ by
\cref{lem:localrel}, and the second term has degree at most $\kappa$, as $V_{\alpha_i}$ is monic of
degree $e_i+1$ in $u_i$.

So for $f=t^\gamma$, the linear system for $R_\gamma$ and $g$, whose unknowns are the coefficients
of $R_\gamma$ and of the combination and whose equations compare the coefficients of all monomials
in $(t,p)$, has a complex solution. Its coefficients are rational, and the ranks of its matrix and
of its augmented matrix do not depend on the field, so it also has a rational solution.
\end{proof}

\begin{algorithm}[Decoder]\label{alg:decode}
Input: $D$ (with $L>0$) and $\varphi_1,\dots,\varphi_d$, as lists of nonzero coefficients.
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item If $d>\kappa$, output the empty list.
\item For every monomial $t^\gamma$ with $\abs\gamma=\kappa+1$, solve the rational linear system of
  \cref{lem:reduce} for $R_\gamma$ and $g$ (\cref{lem:linalg}); if it has no solution, put
  $R_\gamma=0$.
\item Write $E=\{E_0<\dots<E_{\ell-1}\}$, and let $H=L\,h(1)$, $\beta_0=2H+1$ and
  $\lambda(t)=\sum_{i=0}^{\ell-1}\bigl(\coef{x^{E_i}}{b(t)}+H\bigr)\,\beta_0^{\,i}$. Let $\cM$ be the
  set of monomials in $t$ of degree at most $\kappa$, and define the matrix $M\in\Q^{\cM\times\cM}$
  whose column $\mu\in\cM$ is the coefficient vector of the polynomial obtained from $\lambda\mu$ by
  replacing every monomial $t^\gamma$ of degree $\kappa+1$ with $R_\gamma$.
\item Compute the characteristic polynomial $\chi$ of $M$, and a list of natural numbers that
  contains its roots in $[0,\beta_0^\ell)$ (\cref{lem:linalg,lem:introots}).
\item For every $r$ in the list, write $r=\sum_{i=0}^{\ell-1}\rho_i\beta_0^{\,i}$ with digits
  $0\le\rho_i<\beta_0$, and let $b$ be the polynomial with $\coef{x^{E_i}}b=\rho_i-H$ for $i<\ell$ and
  no other terms. Consider the rational linear system in $p$ that says that the coefficients of
  $h\,\Dop P_p-\frac12(\Dop h+b)P_p$ at the exponents in $E_\Phi$ vanish and that
  $\sum_{u\in C}p_u=n$. If it is solvable, take the solution $p$ given by its chart
  (\cref{lem:linalg}), and output the nondecreasing list in which each $u\in C$ occurs
  $\min\{\max\{\lfloor p_u\rfloor,0\},n\}$ times.
\end{enumerate}
\end{algorithm}

The decoder does not check its outputs: the final check of \cref{alg:main} discards the lists that
do not give realizations.

\begin{proposition}[Decoding]\label{prop:decode}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \Cref{alg:decode} runs in time polynomial in the encoding lengths of $D$ and of the
  $\varphi_j$.
\item Suppose that $D$ has a realizing polynomial, that every element of $W$ is centered and has
  simple real residues, that $d\le\kappa$, and that there are good roots for
  $\varphi_1,\dots,\varphi_d$ of total multiplicity at most $\kappa$. Then for every realizing
  polynomial $P$ with $b_P\in W$, the site list of $P$ is in the output of \cref{alg:decode}.
\end{enumerate}
\end{proposition}

\begin{proof}
(b) By \cref{lem:reduce}, the systems of step~2 are solvable, and every $R_\gamma$ found there
satisfies $t^\gamma-R_\gamma\in\cI$. Let $t^*=t_P$. By \cref{lem:genuine}(b),
$R_\gamma(t^*)=(t^*)^\gamma$ for every $\gamma$; so for every $\mu\in\cM$, evaluating the definition
of the column $\mu$ of $M$ at $t^*$ gives $\lambda(t^*)\mu(t^*)=\sum_{\nu\in\cM}M_{\nu\mu}\nu(t^*)$.
That is, the row vector $(\nu(t^*))_{\nu\in\cM}$, whose entry at the monomial $1$ is $1$, is a left
eigenvector of $M$ with eigenvalue
$\lambda(t^*)=\sum_i\bigl(\coef{x^{E_i}}{b_P}+H\bigr)\beta_0^{\,i}$, and $\chi(\lambda(t^*))=0$. By
\cref{lem:genuine}(a), the numbers $\coef{x^{E_i}}{b_P}+H$ are integers in $[0,2H]$, so
$\lambda(t^*)$ is an integer in $[0,\beta_0^\ell)$ whose base-$\beta_0$ digits are these numbers. So
step~5 meets $r=\lambda(t^*)$ and recovers $b=b_P$, as $b_P$ vanishes outside $E$. By
\cref{lem:genuine}(c), the system in $p$ then has the unique solution $p_P$, whose entries are the
multiplicities of the sites of $P$, integers in $[0,n]$; so the output contains the site list of
$P$.

(a) If $d>\kappa$ the algorithm stops at once. Otherwise $d\le\kappa$, and $2^\kappa\le2^8n^8$ since
$2^{\lfloor\log_2n\rfloor}\le n$; so the number of monomials in $t$ of degree at most $\kappa+1$ is
$\binom{\kappa+1+d}{d}\le2^{2\kappa+1}\le2^{17}n^{16}$. The sets $E$, $E_\Phi$ and $E_\Psi$ have at
most $\sum_j\abs{\supp\varphi_j}$, $(2N+1+\abs E)\abs C$ and $\abs C^2+2N+1$ elements. So $\cG$ has
polynomially many elements, and they involve polynomially many monomials in $(t,p)$, of degree at
most $\kappa+1$ in $t$ and at most $2$ in $p$. Their coefficients are coefficients of $h$, of
$\Dop h$ and of the $\varphi_j$, times integers $u\le L$ and halves; so they have polynomial
encoding length. Hence each linear system of step~2 has polynomial size and is solved in
polynomial time, with a solution of polynomial encoding length (\cref{lem:linalg}). The matrix $M$
has order $\abs\cM\le2^{2\kappa}$, and its entries are sums of products of the coefficients of the
$R_\gamma$ with the coefficients of $\lambda$, which have at most $\ell\log_2(2\beta_0)$ bits, where
$\log_2\beta_0=O(\log(2+L)+\log(2+N))$; so $\chi$ is computed in polynomial time
(\cref{lem:linalg}), and its integer roots in polynomial time in $\abs\cM$, the encoding length of
$\chi$ and $\ell\log\beta_0$ (\cref{lem:introots}). There are at most $\abs\cM$ of them, and for each,
step~5 solves one linear system of polynomial size.
\end{proof}

\section{The algorithm}\label{sec:algorithm}

\begin{algorithm}[Turnpike reconstruction]\label{alg:main}
Input: a list $D=(d_1,\dots,d_N)$ of natural numbers.
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item Compute $n$, $L$, the candidate sites $C$ in increasing order, the nonzero coefficients of
  $h$, $s_0$, $c_L$ and $\kappa$.
\item If $L=0$, the only candidate is the list $(0,\dots,0)$ of length $n$; go to step~6.
\item Compute $m=\abs C^2$, $\Tz=s_0^2$ and the equations of \cref{lem:system}(a), and apply
  \cref{prop:restrict}. If it reports $\Req=\emptyset$, output the empty list.
\item Otherwise compute a basis $\varphi_1,\dots,\varphi_d$ of $W$ (\cref{prop:span}(a)).
\item Run \cref{alg:decode} on $D$ and $\varphi_1,\dots,\varphi_d$; its outputs are the candidates.
\item Output the candidates $(x_1,\dots,x_q)$ that pass the following check, without repetitions:
  $q\ge1$, $x_1=0$, $x_1\le x_2\le\dots\le x_q$, and the multiset $\ms{x_j-x_i:i<j}$ equals
  $\ms{d_1,\dots,d_N}$ (compare the numbers of occurrences of each value).
\end{enumerate}
\end{algorithm}

\begin{theorem}[Correctness]\label{thm:correct}
For every list $D$ of natural numbers, the output of \cref{alg:main} enumerates the normalized
realizations of $D$ (\cref{def:enumerates}).
\end{theorem}

\begin{proof}
\emph{Soundness.} Let $(x_1,\dots,x_q)$ be an output list and $X$ the multiset of its entries. The
list is nondecreasing, so $\Delta(X)=\ms{x_j-x_i:i<j}$, which is the multiset of $D$; and $X$ is
nonempty, contains $0$ and has nonnegative elements. So $X$ is a normalized realization of $D$, and
the list is the nondecreasing list of its points. Repetitions are removed in step~6.

\emph{Completeness.} Let $X$ be a normalized realization of $D$. By \cref{lem:bridge}, there is a
realizing polynomial $P$ whose site list is the nondecreasing list of the points of $X$. If $L=0$,
this list consists of $n$ zeros (\cref{lem:realizing}(f)), the candidate of step~2. Let $L>0$. By
\cref{lem:system}(b), $v_P\in\Req$, so step~3 does not stop (\cref{prop:restrict}). By
\cref{prop:span}(b) and~(d), $b_P\in W$, and every element of $W$ is centered and has simple real
residues. By \cref{prop:goodroots}, $d\le\kappa$ and there are good roots for
$\varphi_1,\dots,\varphi_d$ of total multiplicity at most $\kappa$. By \cref{prop:decode}(b), the
site list of $P$ is among the candidates of step~5. In both cases it passes the check of step~6.
\end{proof}

\begin{theorem}[Running time]\label{thm:time}
\Cref{alg:main} runs in time polynomial in the length of the encoding of $D$, on every input.
\end{theorem}

\begin{proof}
Let $\Lambda$ be the length of the encoding of $D$, so that $N\le\Lambda$ and every $d_i$ has at
most $\Lambda$ bits. Then $n\le N+1$, $\abs C\le N+1$, $m\le(N+1)^2$, $s_0\le3N+1$ and
$\kappa\le8\log_2(N+1)+8$, so $m$ and $\Tz$ are polynomial in $\Lambda$, and all numbers computed in
step~1 have polynomially many bits; steps~1 and~2 take polynomial time. Step~3 takes polynomial time
by \cref{lem:system}(a) and \cref{prop:restrict}, and its output has polynomial length. Step~4 takes
polynomial time by \cref{prop:span}(a), and step~5 by \cref{prop:decode}(a); so there are
polynomially many candidates, each of polynomial length. In step~6, computing the differences of
each candidate, comparing multisets and removing repetitions takes polynomial time. None of these
bounds uses \cref{lem:local}, \cref{thm:factorbound} or \cref{prop:goodroots}: each step is polynomial
on every input.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
\Cref{alg:main} is deterministic; it is correct by \cref{thm:correct} and runs in polynomial time
by \cref{thm:time}. Each of its steps is a composition of operations on integers and rationals in
binary, lists and exact linear algebra, which a multitape Turing machine performs within the same
polynomial bounds, up to a polynomial factor; this is carried out in detail in the formalization
(Appendix~\ref{app:lean}).
\end{proof}

\begin{proof}[Proof of \cref{cor:P}]
A list $D$ is realizable if and only if it has a normalized realization, since $X-\min X$ is a
normalized realization whenever $X$ is a realization. By \cref{thm:correct}, this holds if and only
if the output of \cref{alg:main} on $D$ is nonempty. Running \cref{alg:main} and testing whether the
output is empty decides realizability in polynomial time.
\end{proof}

\section{Discussion}\label{sec:discussion}

\paragraph{Efficiency.} We made no attempt to optimize the running time. The ellipsoid searches run
in dimension up to $\abs C^4$ on matrices of order $\abs C^2$, with precision parameters of
$O(\abs C^4)$ bits, and the decoder works with polynomials of degree $\kappa+1$ in up to $\kappa$
variables, where $\kappa\approx8\log_2n$; as $2^\kappa\le2^8n^8$, its multiplication matrix has
order up to $\binom{2\kappa}\kappa\le4^\kappa\le2^{16}n^{16}$, and its reduction systems are larger
still. The algorithm is far from practical, and for practical purposes the backtracking algorithm
of~\cite{SSL90} remains the method of choice. It would be interesting to find a direct way to
compute the space $W$, avoiding the restriction step, and to decode with fewer variables or lower
degrees. Lemke, Skiena and Smith asked for a strongly polynomial algorithm~\cite[\S5]{LSS02}. Our
analysis does not give one: our bounds on the numbers of iterations of the ellipsoid method and of
lattice reduction depend on the bit length of the distances, through the exponents $u-t$ that
appear in the system~\eqref{eq:system}, and so do the sizes of the numbers in the decoder. Whether a
strongly polynomial algorithm exists remains open.

\paragraph{Where exactness is used.} The variants with noisy or missing distances are
NP-hard~\cite{LSS02,CEP03,CE04}, and our method uses exact data in an essential way: the system
$\cA$ contains the matrices $v_Pv_P^\top$ only if the distances are exact, the integrality of $v_P$
drives the restriction, the bound of \cref{thm:factorbound} needs the coefficients of $h$ to be the
exact counts, and
the decoder reads the coefficients of $b_P$ off the digits of an integer eigenvalue.

\paragraph{The constant in $\kappa$.} The size of the decoder is exponential in $\kappa$, and the
constant $8$ in $\kappa$ comes from the base $5/4$ of \cref{thm:factorbound}. With the base
$(1+\sqrt5)/2$ of Schinzel's theorem~\cite{Sch75}, the proof of \cref{prop:goodroots} would give
$e_1+\dots+e_d\le3\log_2n$, and so a multiplication matrix of order $O(n^6)$.

\paragraph{Other spaces.} The beltway problem, for points on a circle~\cite{SSL90,LSS02}, replaces
the identity $P\rev P=h$ by a congruence modulo $x^\ell-1$, and the roots of $h$ by roots of
unity, where the residue argument of \cref{lem:local,prop:goodroots} does not apply directly. We do
not know whether the beltway problem is in $\classP$.

\appendix

\section{Algorithmic tools}\label{app:tools}

We state the known algorithmic results that \cref{sec:restrict,sec:span,sec:decode} use, in the form
in which we use them. The formalization proves its own versions of all of them
(Appendix~\ref{app:lean}). Encoding lengths of rationals, vectors and matrices are taken in binary, with
numerators and denominators; for an oracle algorithm, polynomial time means a number of steps and
oracle calls polynomial in the input length, with queries of polynomial length.

\begin{lemma}[The ellipsoid method with an exact oracle]\label{lem:ellipsoid}
There is an oracle algorithm that, given $d\in\N$ and positive rationals $R$ and $\rho$, and an
oracle that answers each query $c\in\Q^d$ with ``accept'', with ``empty'' or with a nonzero
$g\in\Q^d$, runs in time polynomial in $d$ and the encoding lengths of $R$ and $\rho$, and either
returns a query that the oracle accepted or returns nothing. Let $K\subseteq\R^d$ be a closed convex
set contained in the closed ball of radius $R$ about $0$, and suppose that the oracle is
\emph{valid} for $K$: it answers ``empty'' only if $K=\emptyset$, and every returned $g$ satisfies
$g^\top(x-c)\le0$ for all $x\in K$. If the algorithm returns nothing, then $K$ contains no open ball
of radius $\rho$.
\end{lemma}

\begin{proof}[Source]
For $d=0$ one query suffices. For $d\ge1$ this is the central-cut ellipsoid method of
Grötschel, Lovász and Schrijver \cite[Theorem~(3.2.1)]{GLS93} (after
Khachiyan~\cite{Kha79}), run with $\eps=(\rho/d)^d$ and our oracle, scaling each cut to
$\norm g_\infty=1$, and stopping with no output if the oracle answers ``empty''. Our oracle is a
separation oracle in their sense for every error parameter. The method stops at the first center at
which the oracle asserts membership, and returns it (part~I of the proof of
\cite[Theorem~(3.2.1)]{GLS93}); otherwise it ends with an ellipsoid that contains $K$ and has
volume at most $\eps$. A ball of radius $\rho$ contains a cube of side $2\rho/\sqrt d$, of volume
$(2\rho/\sqrt d)^d>\eps$, so in the second case $K$ contains no such ball.
\end{proof}

\begin{lemma}[Lattice basis reduction in a rational inner product]\label{lem:lll}
There is a polynomial-time algorithm that, given a positive definite rational $d\times d$ matrix
$\Gamma$, returns $T\in\Z^{d\times d}$ with $\det T=\pm1$ and rationals $g_1,\dots,g_d$ such that,
for $H=T^\top\Gamma T$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $0<g_i\le2g_{i+1}$ for $1\le i<d$;
\item $z_j^2g_j\le z^\top Hz$ for every $z\in\Q^d$ with $z_i=0$ for all $i>j$;
\item $H_{ii}\le g_i+\frac14\sum_{j<i}g_j$ for every $i$.
\end{enumerate}
\end{lemma}

\begin{proof}[Source]
Let $b_i=Te_i$ and let $b_i^*$ be the Gram--Schmidt orthogonalization of $b_1,\dots,b_d$ in the
inner product $\ip xy_\Gamma=x^\top\Gamma y$, with $g_i=\ip{b_i^*}{b_i^*}_\Gamma$. The basis
reduction algorithm of Lenstra, Lenstra and Lovász \cite[(1.15)]{LLL82} uses the basis only through
inner products, and computes, starting from the standard basis of $\Z^d$, a basis that is reduced
in the sense of \cite[(1.4), (1.5)]{LLL82} with respect to $\ip\cdot\cdot_\Gamma$; as Grötschel,
Lovász and Schrijver note \cite[p.~148]{GLS93}, the algorithm works for any norm of the form
$x\mapsto\sqrt{x^\top Ax}$ with $A$ positive definite. Multiplying $\Gamma$ by the product of the
denominators of its entries does not change reducedness and makes all Gram determinants positive
integers, which is what the running-time analysis of \cite[(1.26)]{LLL82} uses. For a reduced
basis, (i) and (iii) are the inequalities $g_i\ge g_{i-1}/2$ and
$\norm{b_i}_\Gamma^2=g_i+\sum_{j<i}\mu_{ij}^2g_j\le g_i+\frac14\sum_{j<i}g_j$ in the proof of
\cite[(1.6)]{LLL82}, and (ii) is the inequality in the proof of \cite[(1.11)]{LLL82}: if $z_j$ is
the last nonzero coordinate of $z$, the coefficient of $b_j^*$ in $\sum_iz_ib_i$ is $z_j$.
\end{proof}

\begin{lemma}[Exact linear algebra]\label{lem:linalg}
There are polynomial-time algorithms that, given rational matrices and vectors, compute
determinants, inverses, ranks and characteristic polynomials; select from a list of vectors,
greedily, those not in the span of the earlier ones; and, given $A\in\Q^{r\times c}$ and $b\in\Q^r$, decide whether $Ax=b$ is
solvable and, if so, compute a \emph{chart} of its solutions: $x_0\in\Q^c$, a set $F$ of
coordinates and vectors $\delta_f\in\Q^c$ ($f\in F$) with $(x_0)_{f'}=0$ and
$(\delta_f)_{f'}=[f=f']$ for $f,f'\in F$, such that over every field $K\supseteq\Q$ the solutions
in $K^c$ are exactly the vectors $x_0+\sum_{f\in F}t_f\delta_f$, $t\in K^F$. In particular $t_f$
is the $f$-th coordinate of the solution. All outputs have encoding length polynomial in that of
the input.
\end{lemma}

\begin{proof}[Source]
This is Gaussian elimination over $\Q$, which is polynomial by Edmonds~\cite{Edm67}: all entries
that occur are quotients of minors of the input (Cramer's rule), and a minor of a rational matrix
has encoding length polynomial in that of the matrix, by the bound $\abs{\det M}\le k!\max_{ij}
\abs{M_{ij}}^k$ for integer $k\times k$ matrices, after clearing denominators. The chart is
obtained from a maximal set of linearly independent rows and a set of pivot columns, the free
coordinates being the non-pivot ones. The characteristic polynomial $\det(x\Id-M)$ of a $k\times k$
matrix $M$ is the polynomial of degree $k$ that takes the values $\det(r\Id-M)$ at $r=0,\dots,k$;
its coefficients solve a linear system with the integer Vandermonde matrix of $0,\dots,k$.
\end{proof}

\begin{lemma}[Semidefiniteness test]\label{lem:psdtest}
There is a polynomial-time algorithm that, given a rational symmetric $m\times m$ matrix $M$,
decides whether $M\PSD0$ and, if not, returns $u\in\Q^m$ with $u^\top Mu<0$.
\end{lemma}

\begin{proof}
For a set $S$ of indices with $M_{SS}$ positive definite and $T$ its complement, let
$\Sigma=M_{TT}-M_{TS}M_{SS}^{-1}M_{ST}$ be the Schur complement. For $w\in\Q^T$ the vector $u$ with
$u_T=w$ and $u_S=-M_{SS}^{-1}M_{ST}w$ satisfies $u^\top Mu=w^\top\Sigma w$, and
$x^\top Mx=(x_S-u_S)^\top M_{SS}(x_S-u_S)+w^\top\Sigma w$ for every $x$ with $x_T=w$. Run through
the indices once, adding $i$ to $S$ whenever the diagonal entry of the Schur complement at $i$ is
positive (which keeps $M_{SS}$ positive definite). A diagonal entry
$\Sigma_{ii}=\min\{x^\top Mx:x_i=1,\ x_j=0\text{ for }j\in T\setminus\{i\}\}$ can only decrease as
$S$ grows, so at the end $\Sigma_{ii}\le0$ for all $i\in T$. If some $\Sigma_{ii}<0$, take
$w=e_i$. If all vanish and some $\Sigma_{ij}=\sigma\ne0$, take $w=e_i-\sigma e_j$, for which
$w^\top\Sigma w=-2\sigma^2$. Otherwise $\Sigma=0$ and $M\PSD0$ by the identity above. The entries
of $M_{SS}^{-1}M_{ST}$ and of $\Sigma$ are quotients of minors of $M$, so all numbers have
polynomial encoding length (\cref{lem:linalg}).
\end{proof}

\begin{lemma}[Integer roots]\label{lem:introots}
There is a polynomial-time algorithm that, given a nonzero $f\in\Q[x]$ by the list of its
coefficients and $\Lambda\in\N$ in binary, returns a list of natural numbers that contains every
integer root of $f$ in $[0,\Lambda)$.
\end{lemma}

\begin{proof}[Source]
Multiply $f$ by the common denominator of its coefficients and divide by the content, to obtain a
primitive $g\in\Z[x]$ with the same roots. If $\deg g=0$ return the empty list; otherwise factor $g$
into irreducible factors in $\Z[x]$ with the algorithm of Lenstra, Lenstra and Lov\'asz, which
takes polynomial time \cite[(3.6)]{LLL82}. An integer $r$ is a root of $g$ if and only if the
primitive polynomial $x-r$ divides $g$ in $\Q[x]$, hence in $\Z[x]$ (Gauss's lemma), that is, if and
only if $\pm(x-r)$ is one of the irreducible factors. Return the $r$ with $0\le r<\Lambda$ for which
this is the case.
\end{proof}

\section{The formalization}\label{app:lean}

The formalization is the folder \lean{Turnpike} of the repository
\url{https://github.com/raresbuhai/ai-papers-lean-turnpike}, about
$21{,}000$ lines of Lean~4 in $115$ files, written with Mathlib~\cite{Mathlib}, together with the
folders \lean{Arith}, \lean{LinAlg} and \lean{Ellipsoid} of \lean{Background} (about $5{,}800$
lines in $24$ files: rational arithmetic, linear algebra and the ellipsoid method). The two results
are stated in \lean{Turnpike/Challenge.lean} and proved in \lean{Turnpike/Solution.lean}. The
command
\begin{verbatim}
    lake comparator --inadvisably-no-sandbox --config comparator.json
\end{verbatim}
checks that the proofs establish exactly the stated theorems, and they use only the axioms
\lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. A reader who wants to know what is
proved needs to read only \lean{Challenge.lean}, the multitape Turing machines of CSLib, and
Mathlib. \lean{Challenge.lean} imports nothing else: it restates the definitions of
\lean{Model.lean}, the encodings of \lean{Background/Encoding.lean}, and the notions of polynomial
time and of the class $\classP$ of cslib-frontier, and \lean{lake comparator} checks that these
copies are identical to the definitions the proofs use.

\paragraph{The statements.} \Cref{thm:main} is \lean{Turnpike.enumeration}: there is a function
\lean{A} from \lean{List ℕ} to \lean{List (List ℕ)} with
\lean{Turing.MultiTapeTM.ComputableInPolyTime A encInstance encOutput} and
\lean{Enumerates D (A D)} for every \lean{D}. \Cref{cor:P} is \lean{Turnpike.realizable_mem_P}:
the set \lean{Realizable} belongs to \lean{Cslib.Complexity.P encInstance}. The definitions of
\cref{sec:model} are \lean{distances}, \lean{IsRealization}, \lean{IsNormalized},
\lean{Realizable}, \lean{sites} and \lean{Enumerates} (\cref{def:realization,def:enumerates}),
and \lean{encInstance} and \lean{encOutput} (lists of binary numbers with the self-delimiting
frames described in \cref{sec:model}). A realization is a \lean{Multiset ℝ}; its distance multiset
\lean{distances} is computed from the multiset \lean{X.sym2} of unordered pairs of occurrences, from
which the pairs of an occurrence with itself, at distance $0$, are removed, and \lean{sites l} is the
multiset of entries of the list \lean{l}. Polynomial time is
\lean{Turing.MultiTapeTM.ComputableInPolyTime}: a multitape machine with a binary alphabet and
finitely many states computes the function within time and space bounded by polynomially bounded
functions of the input length.

\paragraph{What is proved there and cited here.} The formalization proves its own versions of the
algorithmic tools that the paper cites (the ellipsoid method with rounding, lattice basis reduction
in a rational inner product, exact linear algebra, the semidefiniteness test and integer root
finding of Appendix~\ref{app:tools}), and of all the standard facts it uses: those on number
fields, the separation theorem, determinant bounds and Cramer's rule come from Mathlib, and Gauss's
lemma for content ideals over a Dedekind domain, with Kronecker's theorem, is proved from Mathlib's
localizations. So nothing in the formal result is assumed. Its running-time proofs are certificates of polynomial time on multitape Turing machines
for every function of the algorithm, on every input, with dimensions and indices in unary, distances
and exponents in binary, and rationals in lowest terms.

\paragraph{Correspondence.} \Cref{tab:lean} lists the Lean declarations that prove the statements of
this paper. Names are relative to the namespace \lean{Turnpike}, except those beginning with
\lean{Background}, \lean{Turing} or \lean{Cslib}.

\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.77\textwidth}@{}}
\toprule
Statement & Lean declarations \\
\midrule
\endfirsthead
\toprule
Statement & Lean declarations \\
\midrule
\endhead
\bottomrule
\endfoot
\cref{thm:main}, \cref{cor:P} & \lean{enumeration}, \lean{realizable_mem_P} \\
\cref{def:realization,def:enumerates} & \lean{distances}, \lean{IsRealization},
  \lean{IsNormalized}, \lean{Realizable}, \lean{sites}, \lean{Enumerates} \\
Encodings, $\classP$ & \lean{encInstance}, \lean{encOutput},
  \lean{Turing.MultiTapeTM.ComputableInPolyTime}, \lean{Cslib.Complexity.P} \\
\midrule
$n$, $L$, \eqref{eq:h}, \eqref{eq:C} & \lean{numPoints}, \lean{diam}, \lean{hPoly}, \lean{candSet},
  \lean{candList} \\
$s_0$, $c_L$, $\kappa$ & \lean{sZero}, \lean{cL}, \lean{sBound} \\
Realizing, \eqref{eq:bP}, centered & \lean{IsRealizingM}, \lean{sitesOf}, \lean{bPoly}, \lean{dOp},
  \lean{IsCentered} \\
Residues, \eqref{eq:hasres} & \lean{residue}, \lean{HasSimpleRealResidues}; zero residues:
  \lean{Roots.eq_zero_of_dvd} \\
\cref{lem:bridge} & \lean{exists_isRealizingM_of_isRealization}, \lean{card_eq_numPoints} \\
\cref{lem:realizing} & (a) \lean{cL_pos}; (c) \lean{mem_candSet_of_coeff_ne_zeroM};
  (d) \lean{isCentered_bPolyM}; (e) \lean{bPoly_add_dOp_hPolyM};
  (f) \lean{sitesOf_of_diam_eq_zero}; site lists: \lean{pairwise_sitesOf} \\
\cref{lem:resprops} & (a) \lean{Roots.map_resOver}; (b) \lean{Roots.HasRes.inv},
  \lean{Roots.residue_inv} \\
\midrule
\eqref{eq:system} & \lean{NG}, \lean{JG}, \lean{bGPoly}, \lean{InSliceM} \\
\cref{lem:system} & (a) \lean{sliceSysM}, \lean{inAff_sliceSysM_iff}, \lean{sliceSysM_polytime};
  (b) \lean{liftVec}, \lean{inSliceM_liftVec}, \lean{bGPoly_liftVecM}; \lean{inSliceM_map_iff} \\
\cref{lem:local} & \lean{hasSimpleRealResidues_bGPolyM}, \lean{LiftM.hasSimpleRealResidues_of_inSliceM};
  steps: \lean{LiftM.exists_gram_of_posSemidef}, \lean{Lift.normCoeff_cc}, \lean{Lift.derivCoeff_cc},
  \lean{LiftM.derivCoeff_cc_mul}, \lean{Lift.eq_zero_of_normCoeff}, \lean{Lift.derivCoeff_eq_zero},
  \lean{Lift.derivCoeff_pred} \\
\midrule
\cref{prop:restrict} & \lean{Restrict.restrict}, \lean{Restrict.restrict_none},
  \lean{Restrict.restrict_some}, \lean{Restrict.restrict_polytime} \\
\eqref{eq:consts}, \cref{alg:round} & \lean{Restrict.bigS}, \lean{Restrict.delta}, \lean{Restrict.aC},
  \lean{Restrict.gammaC}, \lean{Restrict.next}, \lean{Restrict.result}, \lean{Restrict.okBasis},
  \lean{Restrict.Impl.restrict} \\
\cref{lem:separation} & \lean{Restrict.exists_separator} \\
\cref{lem:perturb} & \lean{Restrict.quad_comb_ge} \\
\cref{lem:primal} & \lean{Restrict.valid_primalOracle}, \lean{Restrict.primal_answer},
  \lean{Restrict.ball_subset_primal}, \lean{Restrict.no_req_of_chart_none} \\
\cref{lem:dualball} & \lean{Restrict.dual_exists}, \lean{Restrict.valid_dualOracle},
  \lean{Restrict.ball_subset_dual} \\
\cref{lem:latticestep} & \lean{Restrict.lll_step}, \lean{Restrict.lll_retention},
  \lean{Restrict.lll_diag_le}, \lean{Restrict.properness}, \lean{Restrict.properness_lt_one} \\
Proof of \cref{prop:restrict} & \lean{Restrict.next_some}, \lean{Restrict.next_none},
  \lean{Restrict.restrict_eq_result} \\
\midrule
\cref{prop:span} & \lean{polySpan}; (a) \lean{SpanM.basisWM}, \lean{SpanM.linearIndependent_basisWM},
  \lean{SpanM.basisWM_polytime}; (b) \lean{SpanM.bGPoly_mem_polySpan}, inside
  \lean{Final.mem_candidates}; (c) \lean{SpanM.polySpan_basisWM_le};
  (d) \lean{Final.IsGood}, \lean{Final.isGood_of_mem_span}, \lean{Final.isGood_bGPoly} \\
\cref{lem:psdpert} & \lean{SpanM.Impl.exists_posSemidef_add_smul} \\
\cref{thm:factorbound} & \lean{five_fourths_pow_card_nonrec_le}; steps:
  \lean{FactorBound.map_eq_C_mul_prod_normalizedFactors}, \lean{FactorBound.mul_prod_ite_mul_reverse},
  \lean{FactorBound.embNormSq_eq_of_mul_reverse_eq}, \lean{FactorBound.contentIdeal_mul},
  \lean{FactorBound.isIntegral_coeff_mul_coeff}, \lean{FactorBound.isIntegral_coeff_of_mul_reverse},
  \lean{FactorBound.realEmb_coeff_zero_pos}, \lean{FactorBound.two_pow_mul_sum_powerset},
  \lean{FactorBound.card_le_sum_realEmb}, \lean{FactorBound.card_mul_four_pow_le},
  \lean{FactorBound.card_mul_five_pow_le} \\
\cref{prop:goodroots} & \lean{goodRoots_of_residues}, \lean{GoodRoots}; steps:
  \lean{Roots.numberField_resField}, \lean{Roots.isTotallyReal_resField},
  \lean{Roots.residue_eq_of_minpoly_eq}, \lean{Roots.residue_eq_zero_of_reverse_eq},
  \lean{Roots.span_residueVec_eq_top}, \lean{Roots.residue_inv}, \lean{Roots.rootMultiplicity_inv},
  \lean{Roots.rootMultiplicity_eq_count}, \lean{Roots.exists_goodRoots},
  \lean{Roots.eval_hPoly_pos}, \lean{Roots.card_nonrec_lt_two_mul_sBound},
  \lean{Roots.sum_sq_coeff_hPoly_le} \\
\midrule
\cref{lem:genuine} & (a) \lean{Decode.Impl.abs_coeff_bPoly_le}; (c) \lean{Decode.Impl.eq_C_mul_of_dOp},
  \lean{Decode.Impl.decodeRoot_eq} \\
\cref{lem:localrel} & \lean{Decode.exists_mem_rowSpace}, \lean{Decode.prod_mul_mem_tSpan} \\
\cref{lem:reduce} & \lean{Decode.exists_reduction}, \lean{Decode.Impl.monomial_mem_colSpan},
  \lean{Decode.Impl.chart_isSome}, \lean{Decode.Impl.sum_red} \\
\cref{alg:decode} & \lean{decode}, \lean{Decode.Impl.decode}, \lean{Decode.Impl.red},
  \lean{Decode.Impl.mMat}, \lean{Decode.Impl.charCoefs}, \lean{Decode.Impl.decodeRoot} \\
\cref{prop:decode} & (a) \lean{decode_polytime}, \lean{Decode.Impl.two_pow_sBound_le};
  (b) \lean{mem_decode}, \lean{Decode.Impl.sitesOf_mem_decode}, \lean{Decode.Impl.eval_charpoly_lam},
  \lean{Decode.Impl.lamAt_eq_ofDigits}, \lean{Decode.Impl.digitsOf_ofDigits} \\
\midrule
\cref{alg:main} & \lean{Final.turnpikeAlg}, \lean{Final.candidates}, \lean{Final.candidatesPos},
  \lean{checkSitesM}, \lean{checkSitesM_iff}, \lean{SetupM.checkSitesM_eq_true_iff},
  \lean{checkSitesM_polytime} \\
\cref{thm:correct} & \lean{Final.enumerates_turnpikeAlg}, \lean{Final.exists_mem_turnpikeAlg},
  \lean{Final.mem_candidates} \\
\cref{thm:time} & \lean{Final.turnpikeAlg_polytime} \\
Proof of \cref{cor:P} & \lean{Final.exists_normalized_of_isRealization}, \lean{Final.mem_realizable_iff},
  \lean{Final.realizable_mem_P} \\
\midrule
\cref{lem:ellipsoid} & \lean{Background.Ellipsoid.ellipsoid}, \lean{Background.Ellipsoid.ValidOracle},
  \lean{Background.Ellipsoid.ellipsoid_some}, \lean{Background.Ellipsoid.ellipsoid_none},
  \lean{Background.Ellipsoid.ellipsoid_polytime} \\
\cref{lem:lll} & \lean{LLL.lll}, \lean{LLL.lll_spec}, \lean{LLL.lll_polytime} \\
\cref{lem:linalg} & characteristic polynomials: \lean{Decode.Impl.charCoefs},
  \lean{Decode.Impl.hornerEval_charCoefs}; in \lean{Background.LinAlg}: \lean{chart},
  \lean{chart_some}, \lean{chart_none}, \lean{chart_polytime}, \lean{det_polytime},
  \lean{inv_polytime}, \lean{indepIdx}, \lean{linearIndependent_indepIdx}, \lean{span_indepIdx},
  \lean{indepIdx_polytime} \\
\cref{lem:psdtest} & \lean{Background.LinAlg.psdTest}, \lean{Background.LinAlg.psdTest_none},
  \lean{Background.LinAlg.psdTest_some}, \lean{Background.LinAlg.psdTest_polytime} \\
\cref{lem:introots} & \lean{intRoots}, \lean{hornerEval}, \lean{mem_intRoots}, \lean{intRoots_polytime};
  \lean{IntRoots.Impl.mem_intRoots_of_root}, \lean{IntRoots.dvd_eval_digit_iff},
  \lean{IntRoots.exists_prime_not_dvd} \\
\caption{The statements of the paper and the Lean declarations that prove them (in the namespace
\lean{Turnpike}, unless they begin with \lean{Background}).}\label{tab:lean}
\end{longtable}
\normalsize

\paragraph{Differences between the paper and the formalization.} The mathematics of
\cref{sec:poly,sec:lift,sec:restrict,sec:span,sec:decode} is that of the formalization, with the
same constants. The differences are in the presentation and in the algorithmic tools.
\begin{itemize}
\item \emph{Inversion of residues} (\cref{lem:resprops}(b)). The paper uses Laurent expansions; the
  formalization applies the reflection $p\mapsto x^{2L}p(1/x)$ to the congruence~\eqref{eq:hasres},
  which sends $(x-\alpha)^e$ to a unit multiple of $(x-1/\alpha)^e$.
\item \emph{Real residues} (\cref{lem:local}). The formalization writes $G=B^\top B$ and works with
  explicit coefficient sums of the polynomials $F_\ell$ at the shifted point, without forming them
  as bivariate polynomials, and with $D_z=(\alpha+s)\partial_s$ expanded on coefficients; the factor
  $c_L$ is carried through these sums.
\item \emph{Separation} (\cref{lem:separation}). The formalization applies the geometric
  Hahn--Banach theorem of Mathlib in the space of all $m\times m$ matrices, to the open convex set of
  matrices $G$ for which $G+(\Id-\Pi)-c\Pi$ is uniformly positive definite, rather than in the space
  of matrices supported on $U$.
\item \emph{The restriction loop} (\cref{alg:round}). The formalization runs exactly $m+1$ rounds,
  a round that stops leaving the basis unchanged, and then recomputes the answer of the final
  round. It computes the projector by linear solves, without an inverse. After each lattice step it
  checks that the new basis has at most $m$ vectors with entries at most $S$ in absolute value and
  stops otherwise; the check is proved never to fail when $\Tz\ge1$, and it bounds the size of every
  state on every input, which the running-time certificate uses.
\item \emph{The span $W$} (\cref{prop:span}). The greedy basis of $W$ is computed with charts
  deciding membership in the span of the earlier vectors, and proved equal to the greedy basis of
  \cref{lem:linalg}. The perturbation of \cref{lem:psdpert} is proved with a $G$-orthogonal rational
  basis on rational vectors, and passed to real vectors by density.
\item \emph{Nonreciprocal factors} (\cref{thm:factorbound}). The formalization indexes the
  orientations by the set of reversed factors, and proves the identity of Step~4 for every function
  that satisfies the parallelogram law, by induction on the set of indices. In Step~1 it does not
  compute $\deg Q_y$: for $p(0)\ne0$, $\norm{\sigma p}$ is the coefficient of $x^{\deg p}$ in
  $\sigma(p\rev p)$, so $Q_y\rev Q_y=f\rev f$ gives $\norm{\sigma Q_y}=\norm{\sigma f}$ directly.
  The inequality of arithmetic and geometric means in Step~5 is proved from $\log y\le y-1$.
\item \emph{Good roots} (\cref{prop:goodroots}). The formal statement also assumes $L>0$, which its
  proof does not use.
\item \emph{Decoding} (\cref{sec:decode}). \Cref{lem:localrel} is proved in an abstract commutative
  $\C$-algebra that contains the polynomials in $t$ and the unknowns $p$, and instead of the Laurent
  series $\rho(s)$ the proof multiplies by a polynomial $w$ with
  $(\alpha+s)\,h_1(\alpha+s)\,w(s)\equiv1$ modulo $s^{e+1}$. The passage from $\C$ to $\Q$ in
  \cref{lem:reduce} uses that the chart of \cref{lem:linalg} describes the solutions over every
  field. The formal version of \cref{prop:decode}(b) also assumes that the $\varphi_j$ are linearly
  independent, which good roots imply. The running-time proof bounds the number of monomials through
  $2^\kappa\le256\,n^8$.
\item \emph{Integer roots} (\cref{lem:introots}). The formalization does not factor. Let $F$ be $f$
  with its denominators cleared, and $B=4(b+1)^2+1$, where $b$ is computed from the bit sizes of
  $F$ and $\Lambda$. For every $e$ below the length of the coefficient list of $f$, every modulus
  $p=m+2$ with $m<B$ (not required to be prime) and every $a<B$, it starts from $M=p$ and
  $a\bmod p$ and applies, as many times as $\Lambda$ has bits, the step
  $(M,a)\mapsto(Mp,a+tM)$, where $t<p$ is the largest digit with $M^ep\mid F(a+tM)$; it keeps the
  results that are roots in $[0,\Lambda)$. If $r$ is such a root, $e$ is the order of vanishing of
  $F$ at $r$ and $p$ is a prime that does not divide the first nonzero Taylor coefficient of $F$ at
  $r$, then for every multiple $M$ of $p$ and every integer $w$, $M^ep$ divides $F(r+Mw)$ exactly
  when $p$ divides $w$; so, starting from $r\bmod p$, each step appends the next base-$p$ digit of
  $r$. Such a prime exists below $B$: the Taylor coefficient is a nonzero integer of absolute value
  less than $2^b$, and a Chebyshev-type lower bound for $\operatorname{lcm}(1,\dots,k)$ shows that
  such an integer is not divisible by all primes up to $4(b+1)^2$.
\item \emph{The ellipsoid method} (\cref{lem:ellipsoid}). The paper derives it from
  \cite{GLS93}; the formalization proves its own rounded variant. It uses the update constants of
  dimension $d+1$ (step $1/(d+2)$, $2/(d+2)$ in place of $2/(d+1)$, and the factor
  $(d+1)^2/(d(d+2))$), so that one loop serves every $d\ge1$, and $d=0$ is settled by the first
  query. With $R\le2^a$ and $\rho>2^{-b}$, it starts from the matrix $4^a\Id$, keeps the center and
  the matrix on the grid $2^{-p}\Z$ with $p=2b+3d+10$, runs $2(d+2)(2d(a+b)+1)$ rounds, approximates
  square roots by integer square roots, and replaces the matrix by its exact update times
  $(1+\eps)^3$, rounded down, plus $2d\,2^{-p}\Id$, with $\eps=1/(16(d+1)(d+2))$. Instead of
  volumes it uses determinants: a ball of radius $\rho$ inside the ellipsoid forces $A\PSD\rho^2\Id$,
  which also bounds the rounding error, and $A\PSD c\Id$ implies $\det A\ge c^d$; the matrices are
  compared with those of the exact method. The size of the state is bounded for every oracle.
\item \emph{Lattice basis reduction} (\cref{lem:lll}). The formalization clears denominators,
  $H=s\Gamma$, and recomputes the Gram--Schmidt data at each pass as integer minors $\Delta_k$ and
  $\lambda_{ij}$, with the division-free determinant of Bird~\cite{Bir11} from cslib-frontier. A pass is
  a full size reduction, with coefficients from a rounding recursion, followed by at most one swap
  at the first violation of the Lovász condition, tested on integers as
  $4\Delta_{k+2}\Delta_k+4\lambda_{k+1,k}^2<3\Delta_{k+1}^2$. It runs $3d^2e+1$ passes with
  $e=d+\abs{\enc H}+1$, and a bound check on the entries, proved never to fire for positive definite
  input, keeps every state small on every input.
\item \emph{Linear algebra} (\cref{lem:linalg,lem:psdtest}). Determinants are computed by clearing
  denominators and Bird's algorithm, inverses by the adjugate, linear independence by Gram
  determinants, and charts from pivot rows and columns of greedy bases; the semidefiniteness test
  computes every Schur complement in closed form. Rationals are kept in lowest terms, so that the
  encoding lengths follow from the values, which are quotients of minors.
\end{itemize}

\end{document}